\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{libertinus}
\usepackage{libertinust1math}
\usepackage{zi4}
\usepackage{microtype}
\usepackage{graphicx,booktabs,array,longtable,calc,enumitem}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{xcolor}
\definecolor{link}{HTML}{1757AC}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={The sixth Schur number is at least 538},pdfauthor={Adam McKenna}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{leantheorem}[theorem]{Theorem (Lean)}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\rep}[1]{\langle #1\rangle}
\newcommand{\repo}[2]{\href{https://github.com/mysticflounder/schur-numbers-research/blob/4e93a3971587fcf1380dec60ddd33e01b1fd6ba6/#1}{\texttt{#2}}}
\newcommand{\lean}[2]{\repo{lean/ClassicalSchur/#1.lean}{#2}}
\newcommand{\newlean}[2]{\href{https://github.com/mysticflounder/schur-numbers-research/blob/91ce06d5409553072c8ef466744579efaa23fad5/lean/ClassicalSchur/#1.lean}{\texttt{#2}}}
\newcommand{\latest}[2]{\href{https://github.com/mysticflounder/schur-numbers-research/blob/fc30d5a50d17b40b32eb94bf64628cf66d8a461e/#1}{\texttt{#2}}}
\newcommand{\latestlean}[2]{\latest{lean/ClassicalSchur/#1.lean}{#2}}
\newcommand{\newest}[2]{\href{https://github.com/mysticflounder/schur-numbers-research/blob/e10b995e2f3cbfd8339b72770f2e878cc882a4ca/#1}{\texttt{#2}}}
\newcommand{\newestlean}[2]{\newest{lean/ClassicalSchur/#1.lean}{#2}}
\newcommand{\fork}[2]{\href{https://github.com/Hephaestus-Zero/schur-numbers-research/blob/cb4dd66acd267548dcea81e2df5f596506265325/#1}{\texttt{#2}}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\graphicspath{{figures/}}

\newcommand{\free}{\textcolor{black!20}{\rlap{.}\makebox[\fontcharwd\font`0]{\rule{.8\fontcharwd\font`0}{\fontcharht\font`0}}}}
\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\WordW}{\begin{tabular}{@{}r@{\hskip 10pt}l@{}}
1 & \texttt{\frenchspacing 1214532151 4154552214 1213122344 2151413435 2315124412 2541313532}\\
61 & \texttt{\frenchspacing 2515141312 2334213142 5552231312 3452214421 5133531314 1552443221}\\
121 & \texttt{\frenchspacing 3122432215 1514353321 4121614245 3215141545 5121412163 6214121614}\\
181 & \texttt{\frenchspacing 5641516161 6266661413 1656465161 4166626616 1616266661 6661666666}\\
241 & \texttt{\frenchspacing 6666666636 6161666666 6666666666 6666666666 6666666663 6666666166}\\
301 & \texttt{\frenchspacing 6666161666 6662616666 6626661666 6564656131 4166662616 1615646541}\\
361 & \texttt{\frenchspacing 6121412636 1214121564 5141512354 2416121412 3351415151 2234221312}\\
421 & \texttt{\frenchspacing 2344255141 3135231512 4412254321 3132255524 1312433221 3141515223}\\
481 & \texttt{\frenchspacing 5313145221 4421513253 4314151244 3221312141 2255451415 12354121}\\
\end{tabular}}
\newcommand{\HashW}{480978e53bc151279a08050bdd336b6a5676ea9950c7ae0a58f023551b1e3548}
\newcommand{\WordE}{\begin{tabular}{@{}r@{\hskip 10pt}l@{}}
1 & \texttt{\frenchspacing 1234353131 2432161616 3131313124 3512143241 6135622644 1616564121}\\
61 & \texttt{\frenchspacing 3542451414 1341612565 6214121653 4651254623 1312532361 4165636313}\\
121 & \texttt{\frenchspacing 1253215141 2313131353 5321416323 1313235363 2141552313 1422535121}\\
181 & \texttt{\frenchspacing 6145131514 2261512155 4514144642 5151224566 1514353251 6132351512}\\
241 & \texttt{\frenchspacing 1664315151 3236151235 3431363432 1515123436 3134353215 1632315151}\\
301 & \texttt{\frenchspacing 3466121515 3231615235 5415166542 2151524644 1415455121 5162241513}\\
361 & \texttt{\frenchspacing 1543612153 5224131325 5141236353 2313132361 4123535313 1313214151}\\
421 & \texttt{\frenchspacing 2352131363 6561416323 5213132645 2156435612 1412656521 6143141415}\\
481 & \texttt{\frenchspacing 4245312146 5616144622 6531614234 1215342131 3131361616 1234213135}\\
541 & \texttt{\frenchspacing 34323}\\
\end{tabular}}
\newcommand{\HashE}{2da6fad118daf3bd613f1dd18db26123a8388f94cb017709ae4c2262a536fa50}
\newcommand{\WordG}{\begin{tabular}{@{}r@{\hskip 10pt}l@{}}
1 & \texttt{\frenchspacing 1233221454 3315216216 6166466156 3351612332 2145433122 1521531454}\\
61 & \texttt{\frenchspacing 2216336665 6666666466 3612215255 3145422133 1512531214 4143165162}\\
121 & \texttt{\frenchspacing 1661661461 2213315122 3121445431 2513514514 4142166636 1666236264}\\
181 & \texttt{\frenchspacing 6613122135 1451441421 4313524514 3444543566 6663616664 4142143135}\\
241 & \texttt{\frenchspacing 2451434445 4352552234 1444641666 6313664616 6444143225 5253454443}\\
301 & \texttt{\frenchspacing 2154253134 1241441661 6362666634 6444341542 5313412414 4154153122}\\
361 & \texttt{\frenchspacing 1345641663 2666563166 1241441541 5315213454 4121322151 3312216416}\\
421 & \texttt{\frenchspacing 6566126156 1341441213 5215133122 4541355251 2216316416 6566656663}\\
481 & \texttt{\frenchspacing 3612245413 5125122133 4541223321 6153365166 4661661261 2213345412}\\
541 & \texttt{\frenchspacing 23321}\\
\end{tabular}}
\newcommand{\HashG}{5d85f82416261233057cdbc7bd340a324f765da4ed5a0539ed2dc3eeebebe3d6}
\newcommand{\WordO}{\begin{tabular}{@{}r@{\hskip 10pt}l@{}}
1 & \texttt{\frenchspacing 1234442351 2234442355 1533554135 2163342413 2616324143 2161331414}\\
61 & \texttt{\frenchspacing 3516235142 3355233512 6332243322 6632464326 6633646435 6623554235}\\
121 & \texttt{\frenchspacing 5623355213 5224332261 3241432616 3214133561 6361423556 1355143456}\\
181 & \texttt{\frenchspacing 5333522331 2233624334 2133224433 2513355422 6551245553 3652234622}\\
241 & \texttt{\frenchspacing 3362633424 3322163621 4335556355 1434155265 5533412236 1223342433}\\
301 & \texttt{\frenchspacing 6263322643 2256335554 3155634455 2315223442 2331243342 6332213322}\\
361 & \texttt{\frenchspacing 5332565434 1553165532 4163616523 1412361623 4142316223 3422531255}\\
421 & \texttt{\frenchspacing 3326553245 5326652464 6236662346 4236622334 2233621533 2553324153}\\
481 & \texttt{\frenchspacing 2615341413 3161234142 3616231422 3361253145 4335155324 4432215324}\\
541 & \texttt{\frenchspacing 44321}\\
\end{tabular}}
\newcommand{\HashO}{0b2a5f2b3fb83d2309c91beefdc2671db99c9968815e46a25992685a7b587b3b}
\newcommand{\WordK}{\begin{tabular}{@{}r@{\hskip 10pt}l@{}}
1 & \texttt{\frenchspacing \free{}1\free{}234\free{}566 3156215252 \free{}\free{}\free{}3426523 125\free{}132361 135\free{}264251 24513465\free{}1}\\
61 & \texttt{\frenchspacing 32\free{}564\free{}15\free{} 46\free{}546\free{}\free{}\free{}4 246\free{}5\free{}16\free{}3 6245\free{}\free{}\free{}\free{}5\free{} 4323\free{}16355 2362\free{}14365}\\
121 & \texttt{\frenchspacing 3213\free{}6321\free{} 36\free{}1523625 21325521\free{}\free{} \free{}216256\free{}15 56234\free{}1\free{}\free{}3 516\free{}65\free{}142}\\
181 & \texttt{\frenchspacing 5234\free{}\free{}5\free{}43 \free{}5261\free{}3424 \free{}5\free{}\free{}\free{}6\free{}432 4561355\free{}44 25\free{}\free{}625524 6\free{}1326\free{}\free{}4\free{}}\\
241 & \texttt{\frenchspacing 1\free{}\free{}6231\free{}43 255263\free{}521 1\free{}35\free{}1\free{}532 36\free{}63235\free{}1 \free{}53\free{}1125\free{}3 6255234\free{}13}\\
301 & \texttt{\frenchspacing 26\free{}\free{}1\free{}4\free{}\free{}6 231\free{}642552 6\free{}\free{}5244\free{}55 31654234\free{}6 \free{}\free{}\free{}\free{}\free{}4243\free{} 1625\free{}34\free{}5\free{}}\\
361 & \texttt{\frenchspacing \free{}43\free{}5241\free{}5 6\free{}6153\free{}\free{}1\free{} 4326551\free{}65 2612\free{}\free{}\free{}125 5231252632 51\free{}63\free{}1236}\\
421 & \texttt{\frenchspacing \free{}312356341 \free{}263255361 53234\free{}5\free{}\free{}\free{} \free{}54263\free{}61\free{} 5\free{}6424\free{}\free{}\free{}6 45\free{}64\free{}51\free{}4}\\
481 & \texttt{\frenchspacing 654231\free{}564 3154215246 2\free{}\free{}3116323 1\free{}52132562 43\free{}1\free{}25251 26513665\free{}4}\\
541 & \texttt{\frenchspacing 32\free{}1\free{}}\\
\end{tabular}}
\newcommand{\FamilyTable}{\begin{tabular}{@{}rlrrr@{\hskip 22pt}rlrrr@{}}
\toprule
No. & Family & Fixed & Known words & Size & No. & Family & Fixed & Known words & Size\\
\midrule
1 & Dilate 85, pair 267 & 440 & 23\,594 & 74.5 & 13 & Dilate 373 & 446 & 580\,150 & 11.0\\
2 & Dilate 85, pair 257 & 444 & 17\,811 & 75.8 & 14 & Dilate 487 & 449 & 298\,268 & 3.6\\
3 & Dilate 277 & 438 & 10\,457 & 203.4 & 15 & Dilate 445 & 447 & 28\,237 & 2.1\\
4 & Dilate 1 & 423 & 30\,350 & 111.5 & 16 & Dilate 205, pair 267 & 448 & 15\,282 & 1.9\\
5 & Dilate 433 & 442 & 17\,773 & 70.3 & 17 & Dilate 331 & 446 & 13\,347 & 2.8\\
6 & Dilate 145 & 446 & 13\,687 & 19.3 & 18 & Dilate 349 & 445 & 25\,513 & 4.1\\
7 & Dilate 493, pair 257 & 443 & 15\,678 & 31.6 & 19 & Dilate 493, pair 267 & 445 & 18\,610 & 3.8\\
8 & Dilate 187 & 445 & 9\,935 & 24.3 & 20 & Dilate 25 & 449 & 298\,579 & 2.8\\
9 & Dilate 55 & 444 & 8\,297 & 32.6 & 21 & Dilate 61 & 446 & 110\,133 & 2.5\\
10 & Dilate 205, pair 257 & 447 & 8\,710 & 10.8 & 22 & Dilate 355 & 446 & 12\,171 & 1.3\\
11 & Dilate 421 & 446 & 624\,020 & 7.0 & 23 & Dilate 319 & 447 & 1\,388\,532 & 0.8\\
12 & Dilate 73 & 444 & 37\,078 & 15.2 & & & & &\\
\bottomrule
\end{tabular}}
\newcommand{\FamilyDescriptions}{\begin{tabular}{@{}rlrr>{\raggedright\arraybackslash}p{37mm}>{\raggedright\arraybackslash}p{61mm}@{}}
\toprule
No. & Family & Split & To 131 & Closest & Description\\
\midrule
1 & Dilate 85, pair 267 & 183, 182 & 111 & Dilate 85, pair 257, 4 (433) & In one group with Dilate 85, pair 257.\\
2 & Dilate 85, pair 257 & 215, 182 & 111 & Dilate 85, pair 267, 4 (433) & The word in Goyal's repository completes this pattern. In one group with Dilate 85, pair 267.\\
3 & Dilate 277 & 182 & 110 & Dilate 1, 249 (338) & The largest family. Its pattern splits only $\{182,364\}$.\\
4 & Dilate 1 & none & 108 & Dilate 145, 242 (345) & The fewest fixed positions, $423$. The only pattern that fixes no split pair and no modular sum. The closest pattern of nine others.\\
5 & Dilate 433 & 191, 182 & 99 & Dilate 1, 252 (343) & The fewest fixed positions up to $131$.\\
6 & Dilate 145 & 239, 182 & 106 & Dilate 1, 242 (345) & Closest to pattern~4, and pattern~4 to it, but in another group.\\
7 & Dilate 493, pair 257 & 263, 182 & 107 & Dilate 493, pair 267, 4 (434) & In one group with Dilate 493, pair 267.\\
8 & Dilate 187 & 197, 182 & 108 & Dilate 1, 263 (347) & The largest distance to its closest pattern, $263$.\\
9 & Dilate 55 & 233, 182 & 106 & Dilate 331, 255 (367) & $444$ fixed positions. One of the two closest patterns of Dilate 61.\\
10 & Dilate 205, pair 257 & 209, 182 & 114 & Dilate 205, pair 267, 4 (436) & In one group with Dilate 205, pair 267.\\
11 & Dilate 421 & 225, 182 & 104 & Dilate 1, 251 (349) & E\c{s}er's word completes this pattern.\\
12 & Dilate 73 & 243, 182 & 109 & Dilate 349, 257 (366) & $444$ fixed positions. Closest to Dilate 349, which is closer to Dilate 373.\\
13 & Dilate 373 & 251, 182 & 113 & Dilate 355, 213 (379) & With Dilate 355 the closest two patterns from different groups.\\
14 & Dilate 487 & 227, 182 & 113 & Dilate 1, 257 (352) & The most fixed positions, $449$, with Dilate 25.\\
15 & Dilate 445 & 219, 182 & 109 & Dilate 1, 251 (337) & Our word in \hyperref[tab:O]{Table~\ref*{tab:O}} completes this pattern.\\
16 & Dilate 205, pair 267 & 249, 182 & 110 & Dilate 205, pair 257, 4 (436) & The smaller family in the group with Dilate 205, pair 257.\\
17 & Dilate 331 & 207, 182 & 111 & Dilate 493, pair 267, 249 (360) & $446$ fixed positions. The closest pattern of Dilate 55.\\
18 & Dilate 349 & 237, 182 & 103 & Dilate 373, 254 (362) & $445$ fixed positions. The closest pattern of Dilate 73 and Dilate 25.\\
19 & Dilate 493, pair 267 & 201, 182 & 108 & Dilate 493, pair 257, 4 (434) & The smaller family in the group with Dilate 493, pair 257.\\
20 & Dilate 25 & 185, 182 & 109 & Dilate 349, 258 (368) & The most fixed positions, $449$, with Dilate 487.\\
21 & Dilate 61 & 255, 182 & 110 & Dilate 1, 256 (343)\newline Dilate 55, 256 (367) & The only pattern with two closest patterns.\\
22 & Dilate 355 & 213, 182 & 109 & Dilate 373, 213 (379) & With Dilate 373 the closest two patterns from different groups.\\
23 & Dilate 319 & 261, 182 & 118 & Dilate 1, 254 (349) & The smallest family, with the most fixed positions up to $131$. The only one that needs the colour of $103$ in the check described in the text.\\
\bottomrule
\end{tabular}}
\newcommand{\KnownWords}{3\,606\,212}
\newcommand{\KnownFree}{3\,575\,754}
\newcommand{\KnownNotFree}{30\,458}
\newcommand{\KnownMinS}{2}
\newcommand{\KnownMaxS}{52}
\newcommand{\KnownMinB}{2}
\newcommand{\KnownMaxB}{37}
\newcommand{\KnownBlock}{27}
\newcommand{\KnownOurs}{1\,388\,532}
\newcommand{\KnownPeak}{808\,690}

\title{\bfseries The sixth Schur number is at least 538\\[5pt]
  \large\mdseries Second version, with the improvements to 545 by E\c{s}er and by Goyal,\\
  and the frontier at 546}
\author{Adam McKenna}
\date{December 2026\\[2pt]\small All versions: \href{https://doi.org/10.5281/zenodo.23937655}{doi:10.5281/zenodo.23937655}. Version 1: November 2026, \href{https://doi.org/10.5281/zenodo.24178815}{doi:10.5281/zenodo.24178815}}

\begin{document}
\maketitle

\begin{abstract}\noindent
The Schur number $S(6)$ is the largest $n$ for which $\{1,\dots,n\}$ splits into six
sum-free sets. The first version of this paper proved $S(6)\ge 538$. In December 2026
Onur E\c{s}er proved $S(6)\ge 545$, and a partition of the same length appeared in an
experiment published by Alana Goyal. This version keeps the partition of
$\{1,\dots,538\}$, presents and checks both partitions of $\{1,\dots,545\}$, and
explains how the length 545 is reached. The explanation is a short list of rules, each with a
proof: reflection about 546, the pair $\{182,364\}$ that must break it, the sums that
become harmless when they pass 546, and the multiplications modulo 546 that decide which
sums do. Together they give a recipe: reflect, leave two positions blank, multiply, fill the
blanks and change a few letters. If we reflect either published word or our own word of length 545 and fill the blanks, one more changed letter is enough to reach a proper word of length 545. We then describe the $\KnownWords$ partitions of
$\{1,\dots,545\}$ that we know, all of which have the same shape after a suitable
multiplication, and the $23$ families into which they fall. One pattern of $420$ positions, moved by a multiplication, recognizes all $23$ families. Finally we set out what is known about 546. A six-colouring of
$\{1,\dots,546\}$ must break the reflection in at least four pairs, by a theorem of E\c{s}er, and in at least five if $S(5)\le 160$. It differs from every
partition of the known families in at least 60 positions. Whether one exists is open:
$545\le S(6)\le 1836$.
\end{abstract}

\section{Introduction}\label{sec:intro}

A set $A$ of positive integers is \emph{sum-free} when there are no $x,y\in A$ with
$x+y\in A$; the elements $x$ and $y$ may be equal. The Schur number $S(k)$ is the largest
$n$ such that $\{1,\dots,n\}$ is the union of $k$ sum-free sets. Schur proved that $S(k)$
is finite \cite{Sch16}. The values $S(1),\dots,S(5)$ are $1$, $4$, $13$, $44$ and $160$;
the last is a theorem of Heule \cite{Heu18}. No further value is known. For large $k$, a recent preprint of Korsky \cite{Kor26} gives
$S(k)\ge 2^{(1/2-o(1))\,k\sqrt{\log_2 k}}$, so that $S(k)$ would grow faster than every exponential $C^k$. Its construction gives no new bound for $k=6$.

We write $[n]=\{1,\dots,n\}$ and speak of colours. A colouring $c$ of $[n]$ is
\emph{proper} when no $x,y\ge 1$ with $x+y\le n$ have $c(x)=c(y)=c(x+y)$. So $S(6)\ge n$
says that $[n]$ has a proper colouring with six colours. We also call such a colouring a
\emph{word} of length $n$, and $c(x)$ its letter at $x$.

Four terms are needed for \hyperref[tab:records]{Table~\ref*{tab:records}}; \hyperref[def:rules]{Definition~\ref*{def:rules}} repeats them formally. Let $c$ be a word of length $M-1$.
A pair $\{x,M-x\}$ is \emph{split} when its two members have different colours. A \emph{modular sum} consists of $x$, $y$ and the remainder of $x+y$ on division by $M$, when this remainder is not $0$ and all three have one colour.
A \emph{unit} modulo $M$ is a number $u$ from $1$ to $M-1$ without a common factor with $M$. The \emph{dilate} of $c$ by $u$ is the colouring that gives position $i$ the colour that $c$ gives to the remainder of $ui$ on division by $M$.
So a dilate has the same letters in another order. For $M=7$ and $u=2$, for example, the word $c(1)c(2)c(3)c(4)c(5)c(6)$ becomes $c(2)c(4)c(6)c(1)c(3)c(5)$. A dilate of a proper colouring need not be proper.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{5pt}\begin{tabular}{@{}clllcccc@{}}
\toprule
$S(6)\ge$ & Authors & Date & Source & $M$ & Split pairs & Modular sums & Proper dilates\\
\midrule
536 & Fredricksen, Sweet & 2000 & \cite{FS00} & 537 & 1 & 0 & 356 of 356\\
537 & Chen, Zhu, Long & October 2026 & \cite{CZL26} & 538 & 0 & 0 & 268 of 268\\
538 & McKenna & November 2026 & version 1 & 539 & 14 & 6 & 15 of 420\\
545 & E\c{s}er & December 2026 & \cite{Ese26} & 546 & 3 & 2 & 12 of 144\\
545 & Goyal & December 2026 & \cite{Goy26,GoyR} & 546 & 18 & 13 & 1 of 144\\
\bottomrule
\end{tabular}
\caption{Lower bounds for $S(6)$ since 2000. The last four columns describe one published
word for each bound; the introduction explains the terms. In each case $M$ is one more than the length. The last column counts the units $u$ for which the dilate by $u$ is proper, out of all units modulo $M$.}
\label{tab:records}
\end{table}

\hyperref[tab:records]{Table~\ref*{tab:records}} lists the lower bounds since 2000, and \hyperref[fig:records]{Figure~\ref*{fig:records}} shows the
words. Each is a reflection about its centre, up to a few pairs of
positions. \hyperref[sec:rules]{Section~\ref*{sec:rules}} shows how those pairs and the arithmetic of the centre
restrict the length of a word.

\begin{figure}[tp]
\centering
\includegraphics{records}
\caption{Five record partitions. Each panel has one lane per sum-free set, ordered from the
outermost set to the innermost, and position $M/2$ is in the middle. Black ticks mark the pairs
$\{x,M-x\}$ whose two members lie in different sets.}
\label{fig:records}
\end{figure}

\paragraph{Discovery timeline.}
The bound $S(6)\ge 545$ appears in the preprint of Onur E\c{s}er \cite{Ese26}, released with its
certificate on 12~December 2026. Two days later, on 14~December, Alana Goyal published an article \cite{Goy26} that compares teams of AI
agents with single agents on sixteen problems. One of them is the search for such partitions, and the repository of the article
\cite{GoyR} contains a partition of $[545]$. The file with this partition is also dated 12~December, the day of E\c{s}er's preprint. The article and its
repository take 537 as the previous record and do not refer to version~1 or to E\c{s}er's preprint.
We report the dates that the sources give and draw no conclusion about priority. The bound $S(6)\ge 538$
of version~1 is superseded as a bound. Its partition is still of interest here, because the
comparison with 545 shows which of our choices held the length down.

\paragraph{What is new in this version.}
\hyperref[sec:rules]{Section~\ref*{sec:rules}} proves the rules behind the known 545 families in one place. \hyperref[sec:reach]{Section~\ref*{sec:reach}}
turns them into a recipe and records what our own search missed.
\hyperref[sec:landscape]{Section~\ref*{sec:landscape}} describes the known words of length 545 and their 23 families, shows that one pattern of $420$ positions recognizes all of them, gives lower bounds for the modular and the palindromic variant of
$S(6)$, and compares 545 with the five-colourings of $[160]$. \hyperref[sec:frontier]{Section~\ref*{sec:frontier}} gives the state of the question at 546, with the
results of E\c{s}er on split pairs. The upper bound $S(6)\le1836$ now has a Lean proof. \hyperref[app:program]{Appendix~\ref*{app:program}} describes
the program that found the word of length 538. Version~1 said that a program found it and that AI models wrote the program, but did not describe the program.

\paragraph{Kinds of statement.}
Statements called Lemma, Proposition, Theorem or Corollary are proved here or in the cited paper.
A \emph{Theorem (Lean)} is proved in the Lean~4 proof assistant, in the author's public repository
\cite{SNR} at the commit fixed in \hyperref[sec:data]{Section~\ref*{sec:data}}; we name the Lean theorem and do not repeat the proof. There are three exceptions. \hyperref[thm:small]{Theorem~\ref*{thm:small}} is in a later commit of that repository. The results on the 23 families and on 26 terminal positions that are new since 23~December, and the last row of \hyperref[tab:obstructions]{Table~\ref*{tab:obstructions}}, are in still later ones. Each link goes to the right commit. And
\hyperref[thm:four]{Theorem~\ref*{thm:four}} is in E\c{s}er's fork of it. A
\emph{Computation} was checked by a program on the finite data that it names, and says nothing
beyond those data. The bound $49$ in \hyperref[cor:mask]{Corollary~\ref*{cor:mask}} also rests on a finite check by a program; its full written argument is in the repository of this paper. A \emph{Conjecture} is open.

\section{The partition of \texorpdfstring{\boldmath$\{1,\dots,538\}$}{\{1,...,538\}}}\label{sec:538}

\begin{theorem}\label{thm:538}
$S(6)\ge 538$.
\end{theorem}
\begin{proof}
Let $W$ be the word of \hyperref[tab:W]{Table~\ref*{tab:W}}, and for $i=1,\dots,6$ let $C_i$ be the set of
positions whose letter is $i$. These six sets partition $[538]$, and their sizes are $131$,
$85$, $58$, $67$, $63$, $134$. There are $269^2=72\,361$ pairs $(x,y)$ with $1\le x\le y$
and $x+y\le 538$. For each pair, the letters at $x$, $y$ and $x+y$ are not all the same. So
each $C_i$ is sum-free.
\end{proof}

\begin{table}[ht]
\centering\small
\WordW
\caption{The word $W$ of length 538. Each row starts with the position of its first letter.}
\label{tab:W}
\end{table}

The check takes a few lines in any language (\hyperref[sec:data]{Section~\ref*{sec:data}}), and a Lean proof of the same
statement is part of version~1. The word is close to a reflection about 539: $255$ of the $269$ pairs
$\{x,539-x\}$ have one colour.

Version~1 deduced $R_6(3)\ge 540$, $S(8)\ge 5382$, $S(11)\ge 204\,588$ and
$S(13)\ge 2\,045\,882$ from \hyperref[thm:538]{Theorem~\ref*{thm:538}}. All four bounds are now superseded; see \hyperref[sec:cons]{Section~\ref*{sec:cons}}.

\section{Two partitions of \texorpdfstring{\boldmath$\{1,\dots,545\}$}{\{1,...,545\}}}\label{sec:545}

\begin{theorem}[E\c{s}er \cite{Ese26}; also the word in Goyal's repository \cite{GoyR}]\label{thm:545}
$S(6)\ge 545$.
\end{theorem}
\begin{proof}
Each of the two words in Tables~\ref{tab:E} and~\ref{tab:G} uses six letters. There are
$2\,(1+2+\dots+272)=74\,256$ pairs $(x,y)$ with $1\le x\le y$ and $x+y\le 545$. In each
word, the letters at $x$, $y$ and $x+y$ are never all the same.
\end{proof}

\begin{table}[ht]
\centering\small
\WordE
\caption{E\c{s}er's word \cite[Table~1]{Ese26}. The source uses the letters $0,\dots,5$; here the colours
are named $1,\dots,6$ in the order in which they first occur. The sizes of the six sets are $147$, $80$, $107$, $66$, $83$, $62$.}
\label{tab:E}
\end{table}

\begin{table}[ht]
\centering\small
\WordG
\caption{The word in Goyal's repository \cite{GoyR}, which lists it as six sets, with the same naming of colours. The sizes are $119$, $80$, $78$, $96$, $67$, $105$.}
\label{tab:G}
\end{table}

We checked both words with our own programs, which share no code with the sources. E\c{s}er
also gives a Lean proof. Our repository has another one, the theorem
\lean{SixClosure}{schurNumber\_six\_lower}, which takes its colouring from the family of \hyperref[thm:many]{Theorem~\ref*{thm:many}}.

\paragraph{Search methods.} Both partitions were found by AI agents, in separate runs of the same model, GPT-6.3 Astra, in
OpenAI Codex. E\c{s}er's preprint reports that E\c{s}er initiated the search and that the run repaired a partly reflected colouring
\cite[Sections~1.1 and~3]{Ese26}. Goyal's partition comes from a follow-up run of the experiment, in which one agent worked alone
and without web access. According to the log, its best length was 536 after two rounds, and in the third round it reached 537 and then 545 \cite{GoyR}.

\paragraph{How they compare.} Both words are reflections about 546 up to a few pairs: E\c{s}er's
word breaks 3 of the 272 pairs $\{x,546-x\}$, and Goyal's breaks 18. They look unrelated as printed. After
multiplication by a unit modulo 546 and a renaming of the colours, they differ in $76$ of the 545 positions, and no unit and
renaming bring them closer. \hyperref[sec:landscape]{Section~\ref*{sec:landscape}} documents 23 families of words of length 545, which contain all the words of this length that we know. They are related
through one pattern, which gives a colour to $420$ of the $545$ positions. For every word of the 23 families there is a unit modulo 546 such that, after multiplication by it and a renaming of the colours,
the word has the colours of the pattern at all $420$ positions. So two such words, each multiplied by its own unit and renamed, can differ only at the other $125$ positions. Words of one family have the same unit. They also
agree with each other, before any multiplication and up to the names of the colours, at all fixed positions of the pattern of their family, of which there are $423$ to $449$. E\c{s}er's word and Goyal's word belong to two different families.

\section{The rules}\label{sec:rules}

Fix $M\ge 3$ and let $c$ colour the positions $1,\dots,M-1$. We also read $c$ as a colouring of the
nonzero residues modulo $M$. For a residue $t\ne 0$, let $\rep{t}$ be its representative in
$[M-1]$. For the known words, $M$ is one more than the length: $M=546$ for the words of
length 545.

\begin{definition}\label{def:rules}
For a colouring $c$ as above:
\begin{enumerate}[label=\textbf{\thetheorem\alph*.},ref=\thetheorem\alph*,leftmargin=*]
\item \textbf{Split and matched pairs.} A pair $\{x,M-x\}$ with $x\ne M-x$ is \emph{split} when $c(x)\ne c(M-x)$, and \emph{matched} when $c(x)=c(M-x)$.
\item \textbf{Mirror.} The colouring is a \emph{mirror} about $M$ when no pair is split.
\item \textbf{Modular sum.} A \emph{modular sum} is an unordered pair $\{x,y\}$ of nonzero residues, $x=y$ allowed, with $x+y\not\equiv 0$ and $c(x)=c(y)=c(x+y)$.
\item \textbf{Unit.} A \emph{unit} modulo $M$ is a residue $u$ with $\gcd(u,M)=1$.
\item \textbf{Dilate.} For a unit $u$, the \emph{dilate} of $c$ by $u$, written $D_uc$, is the colouring $i\mapsto c(ui)$, where $ui$ is taken modulo $M$.
This is a colouring of all nonzero residues, because $ui\not\equiv0$ when $i\not\equiv0$.
\end{enumerate}
\end{definition}

A dilate only relabels the residues, so it has the same number of split pairs and the same number of
modular sums as $c$. What changes is the order of the positions, and with it the question
which modular sums are true sums of integers.
\hyperref[fig:definitions]{Figure~\ref*{fig:definitions}} shows all of these terms on one small word.

\begin{figure}[p]
\centering
\includegraphics{definitions}
\caption{The terms of \hyperref[def:rules]{Definition~\ref*{def:rules}} for $M=10$ and the proper word $c=122133223$. A coloured square shows the colour, and the small number is the position. A solid box marks a true sum in one colour, which makes a word improper; a dashed box marks a modular sum that is not a true sum.
(a) An arc joins $x$ and $10-x$: solid when the pair is matched, dashed when it is split. Position 5 is its own partner. (b) A mirror about 10.
(c) Positions 5, 6 and 9 all have colour 3. The number $6+9=15$ lies beyond the last position, so this sum does not make $c$ improper. But 15 is the residue 5 modulo 10, so $\{6,9\}$ is a modular sum. The pale squares repeat the word: position 15 is position 5 again.
(d) The number 3 is a unit: the remainders of $3i$ reach every position once. The number 2 is not: those of $2i$ reach 0 and then repeat.
(e) The dilate $D_3c$ moves the positions 6, 9 and 5 to 2, 3 and 5. The modular sum is now the true sum $2+3=5$, so $D_3c$ is not proper.
(f) The dilates by 1 and 7 are proper, and those by 3 and 9 contain a true sum. In \hyperref[tab:records]{Table~\ref*{tab:records}}, $c$ would have 2 split pairs, 1 modular sum and ``2 of 4'' proper dilates.}
\label{fig:definitions}
\end{figure}

\subsection{Reflection halves the problem}

\begin{lemma}\label{lem:mirror}
Let $c$ be a mirror about $M$.
\textup{(a)} If $c$ is proper on $[M-1]$, then it has no modular sum.
\textup{(b)} If $c$ has no modular sum, then every dilate of $c$ is proper on $[M-1]$.
\end{lemma}
\begin{proof}
(a) Let $x,y,z\in[M-1]$ have one colour with $x+y\equiv z$. If $x+y=z$, then $c$ is not proper. Otherwise
$x+y=z+M$. Then $M-y$ has the colour of $y$, and $z+(M-y)=x$ is a sum of integers in
one colour, so again $c$ is not proper.
(b) A sum $i+j=k$ in one colour of $D_uc$ gives the modular sum $\{ui,uj\}$ of $c$.
\end{proof}

Part (b) does not use the reflection. It holds for every colouring without modular sums.

A mirror is fixed by about half of its letters, so reflection halves the number of unknowns.
Fredricksen and Sweet searched among such symmetric partitions, and they noted that multiplication by a unit
gives another one \cite[p.~2]{FS00}. The word of length 537 is a mirror about 538.

\subsection{A centre divisible by 3 forces a split pair}

\begin{lemma}\label{lem:three}
If $c$ is proper on $[n]$ and $2m\le n$, then $c(m)\ne c(2m)$. So if $M=3m$, a proper colouring
of $[M-1]$ splits the pair $\{m,2m\}$, and it is not a mirror about $M$.
\end{lemma}
\begin{proof}
$m+m=2m$, and $M-m=2m$.
\end{proof}

For $M=546$ this is the pair $\{182,364\}$, since $182+182=364$. Multiplication by a unit
$u$ does not move the obstruction: $u\equiv\pm1\pmod 3$, so $um\equiv\pm m\pmod{3m}$. The obstruction is not new. Fredricksen and Sweet \cite[p.~2]{FS00} allow
this one pair to be split in their symmetric partitions, and E\c{s}er \cite[Section~3]{Ese26} states the obstruction for every centre $3m$. The
program that found the word of length 538 used the lemma to skip such centres. That was too strong. The lemma excludes exact mirrors about
multiples of 3. It does not exclude words with that one pair split, and the word of length 536 has been an example since 2000: $537=3\cdot179$, and its only split pair is
$\{179,358\}$. \hyperref[fig:folded]{Figure~\ref*{fig:folded}} shows the same situation for four colours, where $S(4)=44$ and $45=3\cdot15$.
There are $273$ proper four-colourings of $[44]$ up to the names of the colours \cite{FS00,Heu18}. Each splits at most six pairs about 45, and for
$24$ of them $\{15,30\}$ is the only split pair.

\begin{figure}[ht]
\centering
\includegraphics{folded}
\caption{Two proper four-colourings of $[44]$, folded so that $x$ stands above $45-x$. (a) Only the
compulsory pair $\{15,30\}$ is split, and there is no modular sum. (b) The letter at 33 is
changed. Now $33+33=45+21$ is a modular sum, but not a sum of integers in $[44]$, so the word is
still proper. As \hyperref[prop:split]{Proposition~\ref*{prop:split}} requires, its summand 33 lies in a split pair.}
\label{fig:folded}
\end{figure}

\subsection{A sum that passes the centre is harmless}

A modular sum $\{x,y\}$ is \emph{ordinary at $u$} when
$\rep{u^{-1}x}+\rep{u^{-1}y}<M$, and it \emph{wraps at $u$} otherwise.

\begin{proposition}\label{prop:wrap}
Let $u$ be a unit modulo $M$. The longest proper prefix of $D_uc$ has length
\[
 \min\bigl\{\rep{u^{-1}(x+y)}\;:\;\{x,y\}\text{ is a modular sum that is ordinary at }u\bigr\}-1,
\]
and it has length $M-1$ when every modular sum wraps at $u$.
\end{proposition}
\begin{proof}
If $i+j=k\le M-1$ in one colour of $D_uc$, then $\{ui,uj\}$ is a modular sum of $c$. It is ordinary at
$u$, because $\rep{u^{-1}ui}+\rep{u^{-1}uj}=i+j<M$, and $k=\rep{u^{-1}(ui+uj)}$. Conversely, let
$\{x,y\}$ be ordinary at $u$, and put $i=\rep{u^{-1}x}$ and $j=\rep{u^{-1}y}$. Then
$i+j<M$ is the representative of $u^{-1}(x+y)$, and $i$, $j$, $i+j$ have one colour in $D_uc$.
So the numbers in the set are the positions at which a sum in one colour ends. The first
of them bounds the prefix.
\end{proof}

The words of length 536 and 537 in \hyperref[tab:records]{Table~\ref*{tab:records}} have no modular sum and do not need this rule.
The words of length 538 and 545 have modular sums, and they are proper because each of those sums wraps. A word that stops early in one order of the
residues can be proper to the end in another order. \hyperref[fig:dilation]{Figure~\ref*{fig:dilation}} shows this for a word from
our own search.

\begin{figure}[ht]
\centering
\includegraphics{dilation}
\caption{The same word can fail in one order and be proper in another. Take our stored search word, completed by reflection (\hyperref[sec:missed]{Section~\ref*{sec:missed}}), and reorder it by each of the $144$ units $u$ modulo $546$, the multipliers. Top: how far each
reordered word is proper. Only $12$ reach $545$. Bottom: the reason. The word has just two modular sums. A bar shows the two summands end to end, after the reordering. If the bar ends before $546$, it is a true sum in one colour, and the word breaks there. If it passes $546$, it does no harm.
In the stored order one bar ends at $535$, so the word is proper only up to $534$. With the multiplier $103$ both bars pass $546$, and the word is proper up to $545$. This is \hyperref[prop:wrap]{Proposition~\ref*{prop:wrap}}.}
\label{fig:dilation}
\end{figure}

\begin{corollary}\label{cor:half}
A modular sum of $c$ is ordinary at one of the units $u$ and $-u$ and wraps at the other. So if $c$ has a modular sum, then at most
half of its dilates are proper on $[M-1]$.
\end{corollary}
\begin{proof}
For a residue $t\ne0$ we have $\rep{-t}=M-\rep{t}$. So the two numbers $\rep{u^{-1}x}+\rep{u^{-1}y}$ and $\rep{-u^{-1}x}+\rep{-u^{-1}y}$ add to
$2M$. Neither is $M$, because $x+y\not\equiv0$. So one of them is less than $M$ and the other is greater. By
\hyperref[prop:wrap]{Proposition~\ref*{prop:wrap}}, at most one of $D_uc$ and $D_{-u}c$ is proper on $[M-1]$, and $u\not\equiv-u$ because $M\ge3$.
\end{proof}

\subsection{Where the modular sums can sit}

\begin{proposition}\label{prop:split}
Suppose that some dilate of $c$ is proper on $[M-1]$. Then both summands of every
modular sum lie in split pairs. If $c$ has $s$ split pairs, it has at most $s(s+1)/2$
modular sums.
\end{proposition}
\begin{proof}
Replace $c$ by the proper dilate; split pairs and modular sums correspond. Now let $x+y\equiv z$ be a modular
sum, with $x,y,z\in[M-1]$. It is not a sum of integers, so $x+y=z+M$. If $c(M-x)=c(x)$, then
$z+(M-x)=y$ is a sum of integers in one colour, which is not possible. So $\{x,M-x\}$ is split,
and by symmetry so is $\{y,M-y\}$.

For the count, let $p,q<M/2$ be the smaller members of two split pairs, $p\ne q$. A modular sum with one summand in
each pair is $\{M-p,M-q\}$, or $\{p,M-q\}$ with $p>q$, or $\{M-p,q\}$ with $q>p$, because the
integers must add to more than $M$. The last two exclude each other. The first and the second
together would give $c(M-p)=c(M-q)=c(p)$, and the first and the third would give
$c(M-q)=c(M-p)=c(q)$; both contradict that the pairs are split. So there is at most one such sum. Inside one split pair the only possible
sum is $\{M-p,M-p\}$, since $p+p<M$ and $p+(M-p)=M$. This gives at most
$s(s-1)/2+s$ modular sums.
\end{proof}

\hyperref[fig:positions]{Figure~\ref*{fig:positions}}(a) shows the first part of the proof on the word of \hyperref[fig:definitions]{Figure~\ref*{fig:definitions}}.

\begin{figure}[p]
\centering
\includegraphics{positions}
\caption{The rules of Sections 4.4 to 4.7 on small words. Colours and boxes are as in \hyperref[fig:definitions]{Figure~\ref*{fig:definitions}}. (a) The word $c=122133223$ with $x$ above $10-x$; position 5 is its own partner. Its modular sum $\{6,9\}$ uses one position of each split pair.
On the right, 4 gets the colour of 6, so that $\{4,6\}$ is matched. Then $4+5=9$ is a true sum.
(b) An arc joins a pair with sum 10 in one colour, and $5+5$ counts as well. Position 10 cannot have such a colour. In the mirror of \hyperref[fig:definitions]{Figure~\ref*{fig:definitions}}(b) this blocks all three colours. In $c$ it blocks 2 and 3 but not 1.
(c) A proper word of length 11. The punctured mirror leaves the compulsory pair $\{4,8\}$ blank, keeps the positions up to 6 and reflects them. It has no modular sum.
(d) The first five letters of the word of (c) are fixed. A cross marks a colour that condition (i) of \hyperref[lem:upper]{Lemma~\ref*{lem:upper}} removes: 8 cannot have colour 3, for example, because $4+4=8$. An arc joins two positions that condition (ii) does not allow to have that colour together: if 7 and 8 had colour 1, then $1+7=8$ would be a true sum. The last row is one choice that satisfies both conditions.}
\label{fig:positions}
\end{figure}

Under the hypotheses of the proposition, the bound is never attained when $M=3m$. The pair $\{m,2m\}$ is split by \hyperref[lem:three]{Lemma~\ref*{lem:three}}. The only possible modular sum inside it is $2m+2m\equiv m$, and
$c(m)\ne c(2m)$. So there are at most $s(s+1)/2-1$ modular sums.

\begin{corollary}\label{cor:one}
Let $M=3m$, let some dilate of $c$ be proper on $[M-1]$, and let $\{m,2m\}$ be the only split
pair. Then $c$ has no modular sum, and every dilate of $c$ is proper on $[M-1]$.
\end{corollary}
\begin{proof}
By \hyperref[prop:split]{Proposition~\ref*{prop:split}} both summands lie in $\{m,2m\}$, and they have one colour, so they are equal. But
$m+m=2m$ and $2m+2m\equiv m$, and $m$ and $2m$ have different colours. So there is no modular sum, and
\hyperref[prop:wrap]{Proposition~\ref*{prop:wrap}} applies at every unit.
\end{proof}

\hyperref[cor:one]{Corollary~\ref*{cor:one}} explains the first row of \hyperref[tab:records]{Table~\ref*{tab:records}}: all $356$ dilates of the word of length
536 are proper. It does not apply to the known words of length 545 (\hyperref[sec:landscape]{Section~\ref*{sec:landscape}}). Each of them has a second
split pair and at least two modular sums, so at most half of its dilates are proper by \hyperref[cor:half]{Corollary~\ref*{cor:half}}. For the two
published words the numbers are 12 and 1 of 144.

\subsection{Why a word stops}

\begin{lemma}\label{lem:block}
Let $c$ be proper on $[M-1]$. The colouring that gives $M$ the colour $a$ and keeps all other letters is
proper on $[M]$ when no pair $\{x,M-x\}$ has both members of colour $a$ (including $x=M/2$ when
$M$ is even), and it is not proper otherwise. In particular, in a proper colouring of $[M]$, every
position below $M$ with the colour of $M$ lies in a split pair.
\end{lemma}
\begin{proof}
The new sums are $x+(M-x)=M$.
\end{proof}

We say that a pair $\{x,M-x\}$ whose members both have colour $a$ \emph{blocks} $a$ at $M$; here $x=M/2$ is allowed. Reflection creates blocking pairs: a mirror
blocks each of its colours at $M$. So a mirror about $M$ that uses all six colours stops at
$M-1$, and a longer word needs another centre (\hyperref[fig:positions]{Figure~\ref*{fig:positions}}(b)). E\c{s}er's word has between 31 and
73 blocking pairs in each colour at 546, and Goyal's between 30 and 56.

\subsection{Punctured mirrors}

By \hyperref[lem:three]{Lemma~\ref*{lem:three}} an exact mirror about 546 is not possible. The nearest possible object leaves the
compulsory pair blank.

\begin{definition}
Let $M=3m$. A \emph{punctured mirror} is a mirror colouring of the nonzero residues other than $m$ and $2m$. The
punctured mirror \emph{of} a word $c$ takes the letters of $c$ at the positions
$x\le M/2$, $x\ne m$, and reflects them.
\end{definition}

\hyperref[fig:positions]{Figure~\ref*{fig:positions}}(c) shows a small example.

\begin{lemma}\label{lem:punctured}
Let $M=3m$, let $c$ be proper on $[M-1]$, and suppose that its punctured mirror has a modular sum.
Then there are $x,y,z\le M/2$, none of them $m$, with one colour in $c$ and $x+y+z=M$, and all three pairs $\{x,M-x\}$,
$\{y,M-y\}$, $\{z,M-z\}$ are split in $c$.
\end{lemma}
\begin{proof}
Replace each residue $t$ of the modular sum by $\min(t,M-t)$. This gives $x,y,z\le M/2$ of one
colour, none equal to $m$, with $\pm x\pm y\pm z\equiv0$ for some choice of signs. If the signs are not all equal, then, after a change of names, $x+y\equiv z$ with
$0<x+y\le M$ and $0<z\le M/2$, so $x+y=z$. This contradicts that $c$ is proper. So $x+y+z\equiv0$, and
$0<x+y+z\le 3M/2$ gives $x+y+z=M$. Then $x+y=M-z$ is a position of $c$, and
$c(M-z)\ne c(z)$ because $c$ is proper. The same holds for $x$ and $y$.
\end{proof}

The three numbers $x,y,z$ are not all equal, since none of them is $m$, and $\{m,2m\}$ is split as well. So the punctured mirror of a word with
at most two split pairs has no modular sum. With more split pairs a modular sum is possible, but only among the split pairs, and $\KnownNotFree$ of the known words
of \hyperref[sec:landscape]{Section~\ref*{sec:landscape}} have one. The
punctured mirrors of both words of \hyperref[sec:545]{Section~\ref*{sec:545}} have no modular sum. Such an object is easier to
search for than a proper word: for $M=546$ it has $272$ unknown letters, and by the argument of \hyperref[lem:mirror]{Lemma~\ref*{lem:mirror}}(b) all of its
$144$ dilates are again free of modular sums.

\subsection{The upper half is an easy problem}

\begin{lemma}[after {\cite[Section~3]{Ese26}}]\label{lem:upper}
Let $h\le n\le 2h+1$ and let $c$ be proper on $[h]$. An assignment of colours to $h+1,\dots,n$ extends
$c$ to a proper colouring of $[n]$ when both conditions hold, and in no other case:
\begin{enumerate}[label=\textup{(\roman*)}]
\item no $z>h$ has the colour of two positions $x\le y\le h$ with $x+y=z$ and $c(x)=c(y)$;
\item no $z<z'$ above $h$ have one colour together with the position $z'-z$.
\end{enumerate}
\end{lemma}
\begin{proof}
Two positions above $h$ add to at least $2h+3>n$ if they are different and to at least $2h+2>n$ if
they are equal. So a sum in one colour that ends above $h$ has at most one summand above $h$. If it has none, it violates (i). If
it has one, call it $z$ and the total $z'$; then $z'-z\le n-h-1\le h$, and it violates (ii). Conversely, a violation of (i) or of (ii) is
a sum in one colour.
\end{proof}

E\c{s}er uses $n=545$ and $h=273$, and states that the two conditions suffice. Condition (i) removes colours from single positions and (ii)
restricts pairs of positions, so the upper half is a list-colouring problem with constraints on at
most two positions (\hyperref[fig:positions]{Figure~\ref*{fig:positions}}(d)). This is much smaller than the original problem, where a constraint
concerns up to three positions.

\section{Reaching 545}\label{sec:reach}

\subsection{The recipe}

The rules combine into a procedure for a centre $M=3m$.

\begin{enumerate}
\item \textbf{Reflect.} Find a punctured mirror about $M$ without modular sums.
\item \textbf{Multiply.} Form its dilates by all units modulo $M$. None has a modular sum.
\item \textbf{Fill.} Give $m$ and $2m$ two different colours.
\item \textbf{Repair.} Change a few letters, without keeping the reflection, until the word is
proper. \hyperref[lem:upper]{Lemma~\ref*{lem:upper}} allows the two halves to be treated one after the other.
\item \textbf{Read off all orders.} Reflect and multiply the result, too, and keep the longest proper prefix over all
units (\hyperref[prop:wrap]{Proposition~\ref*{prop:wrap}}).
\end{enumerate}

\paragraph{An example.} E\c{s}er's reconstruction \cite[Section~3]{Ese26} is a short
instance. In the names of \hyperref[tab:E]{Table~\ref*{tab:E}}, start from the first $273$ letters and reflect them.
The only sum in one colour is $182+182=364$. Give 364 the colour 3 instead of 1. Now the only
such sum is $43+321=364$. Give 321 the colour 5 instead of 3. Now there is none, and the word is proper on
$[545]$. It has the two split pairs $\{182,364\}$ and $\{225,321\}$. The printed word also changes
position 545 from 1 to 3, which is not needed. \hyperref[prop:split]{Proposition~\ref*{prop:split}} can be seen at work: the two modular sums of the
printed word are $225+364\equiv43$ and $321+321\equiv96$, and their summands
$225$, $364$ and $321$ all lie in split pairs.

\begin{computation}\label{comp:recipe}
Take the punctured mirrors of E\c{s}er's word, of Goyal's word and of the search word of
\hyperref[sec:missed]{Section~\ref*{sec:missed}}. None has a modular sum. For each of the three, filling the two blanks and
changing exactly one further letter gives a proper word of length 545 at $24$ of the $144$ units. At
no unit is the filling alone enough. For the words as printed in Tables~\ref{tab:E}, \ref{tab:G} and~\ref{tab:O}, the unit $1$ is one of the $24$.
\end{computation}

So for these three punctured mirrors the last step to 545 is very short, at the right units. At the other $120$ units more than one change is
needed, and a search that works at one fixed unit is likely not to see that it is close. The short last step is not a general rule. For one known word with eight split pairs, the punctured mirror has no modular sum, but at no unit
is a single further change enough.

\subsection{One shape in three orders}

The words of length 537 and 538 in \hyperref[fig:records]{Figure~\ref*{fig:records}} have a large set in the middle and five sets
around it, the shape of Schur's construction $S(k+1)\ge3S(k)+1$. The words of length 545 seem not to have it. This is an
effect of the order. For each of them there is a unit that gathers one colour in the middle block
(\hyperref[fig:nested]{Figure~\ref*{fig:nested}}). In that order the three words are nearly the same, but none of them
is proper to 545: two stop at 534 and one at 361. The order that shows the structure is not the order in
which the word is proper, and this holds for every known word (\hyperref[comp:list]{Computation~\ref*{comp:list}}(c)).

\begin{figure}[t]
\centering
\includegraphics{nested}
\caption{The two published words and our search word, each after the dilation that gathers one
colour between 158 and 388. The colours are matched to those of the search word. The vertical line
marks the end of the longest proper prefix. After reflection of the last eleven letters
the search word agrees with E\c{s}er's word at 509 of the 545 positions and with Goyal's at 468.}
\label{fig:nested}
\end{figure}

\subsection{From 538 to 545: what changed}\label{sec:changes}

\hyperref[tab:changes]{Table~\ref*{tab:changes}} compares the decisions in the program search that found the word of length 538
(\hyperref[app:program]{Appendix~\ref*{app:program}}) with those that lead to 545. The rules of
\hyperref[sec:rules]{Section~\ref*{sec:rules}} explain the choices on the right.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright}p{.13\linewidth}>{\raggedright}p{.37\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}@{}}
\toprule
Decision & Our search for 538 and 539 & What led to 545\\
\midrule
Centre & Lengths $L$ with $3\mid L+1$ were skipped in the symmetric stage, because no exact mirror exists. &
A multiple of 3 is allowed. One pair is split by force (\hyperref[lem:three]{Lemma~\ref*{lem:three}}); the lemma puts no condition on the others.\\
\addlinespace
Symmetry & Exact mirror first, then growth without symmetry. & Mirror with two blanks, then a few more
split pairs (\hyperref[lem:punctured]{Lemma~\ref*{lem:punctured}}).\\
\addlinespace
Modular sums & A mirror has none, so none were counted. & Every known word has at least two. Each must wrap
(\hyperref[prop:wrap]{Proposition~\ref*{prop:wrap}}), and its summands lie in split pairs (\hyperref[prop:split]{Proposition~\ref*{prop:split}}).\\
\addlinespace
Order of the positions & One order, the one in which the program wrote the word. & All $\varphi(M)$ dilates. The good
units are a small part: 12 of 144 for E\c{s}er's word, one for Goyal's.\\
\addlinespace
Score & Longest proper prefix as written, towards a fixed length. & Longest proper prefix over all
dilates of the reflected word, with no fixed length.\\
\addlinespace
Completion & Letters added one at a time. & Lower half first, then the upper half as a problem with
constraints on at most two positions (\hyperref[lem:upper]{Lemma~\ref*{lem:upper}}).\\
\bottomrule
\end{tabular}
\caption{Search decisions behind 538 and behind 545.}
\label{tab:changes}
\end{table}

\subsection{What our search missed}\label{sec:missed}

Our search aimed at the length 538 until version~1 and at 539 after it. In almost all runs it scored a word by its longest proper prefix as written.
E\c{s}er's preprint describes a reindexing by 305 modulo 546. After reading it we applied the same idea to words that our search had stored,
on 13~December 2026:
\begin{quote}
keep the letters $1,\dots,534$; set $c(x)=c(546-x)$ for $x=535,\dots,545$; form all $144$ dilates.
\end{quote}
Stored words that had stopped at 534 became proper words of length 545.
We had singled out sixteen such words as one family. They come from runs that began between 30~October and 1~November 2026, and five of them convert. A
later scan of the logs of the loop that wrote the programs found $30$ such words, of which $11$ convert. The stored runs of program 1076 (\hyperref[app:program]{Appendix~\ref*{app:program}})
contain more: $98$ of their final words are of this kind, and $57$ of those convert. The earliest word that converts is the
search word of Figures~\ref{fig:dilation} and~\ref{fig:nested}, logged on 31~October 2026 at 00:32 UTC. Its dilate by 103 is
\hyperref[tab:O]{Table~\ref*{tab:O}}. In a later benchmark of $14\,400$ runs that started from no stored word, $22$ final
words were near-mirrors about 546, and $11$ of them convert. That is one word of length 545 for each $9.7$
CPU hours.

\begin{table}[ht]
\centering\small
\WordO
\caption{Our word of length 545, formed on 13~December 2026 from a stored search word. The sizes are $64$, $112$, $142$, $77$, $83$, $67$.}
\label{tab:O}
\end{table}

We did not know before 13~December that these words convert, no record of ours shows a word of length 545 before that date, and
we claim no priority for the bound. The point is methodological. The structure needed for 545 had been in
the output of the program for six weeks. The score did not show it, because \hyperref[prop:wrap]{Proposition~\ref*{prop:wrap}} was not part of the score.
Our records give about $2\,119$ CPU hours for attempts to complete the first 64 letters of fifteen such words in their written order, and $661$ CPU
hours for a search for near-mirrors about 540, control runs included. The counts in this subsection come from our search records, which are not
public, and the reader can check only the word of \hyperref[tab:O]{Table~\ref*{tab:O}}.

\section{The known words of length 545}\label{sec:landscape}

After 13~December we collected words of length 545 from repairs, changes of single
letters, dilations and new searches. On 29~December 2026 our database held
$\KnownWords$ of them, distinct up to the names of the colours. We call these the \emph{known words}. The two lists in the repository \cite{SNR} contain $149\,175$ of them; the
others are not public. The known words are not an independent sample, since most were derived from other known words.

\begin{computation}\label{comp:list}
For the $\KnownWords$ known words, with $M=546$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each is proper on $[545]$. It has between $\KnownMinS$ and $\KnownMaxS$ split pairs and between $\KnownMinB$ and $\KnownMaxB$ modular sums.
\item Each colour is blocked at 546 by at least $\KnownBlock$ pairs.
\item Over the $144$ dilates of a word, the latest position at which a colour occurs for the first time is $158$. No dilate in which a colour starts at $158$ is proper on $[545]$.
\item The punctured mirrors of $\KnownFree$ of the words have no modular sum.
\end{enumerate}
\end{computation}

\begin{figure}[ht]
\centering
\includegraphics{landscape}
\caption{How far the $\KnownWords$ known words of length 545 are from an exact mirror. Each square stands for all known words with the given number of split pairs and of modular sums, and its shade
shows how many there are, on a logarithmic scale. A white place has none. Most words are at the lower left: $63\,\%$ have at most six split pairs. The fullest square, with four split pairs and two modular sums, holds $\KnownPeak$ words.
No proper word can lie in the grey area, by the bound $s(s+1)/2$ of \hyperref[prop:split]{Proposition~\ref*{prop:split}}. The orange line is the largest number of modular sums among all words of the 23 families of \hyperref[comp:patterns]{Computation~\ref*{comp:patterns}}, known or not. The dots mark the words of Tables~\ref{tab:E}, \ref{tab:G} and~\ref{tab:O}.}
\label{fig:landscape}
\end{figure}

The cluster at the lower left of \hyperref[fig:landscape]{Figure~\ref*{fig:landscape}} shows where we searched, not where the words are. Over all words of the 23 families the mean number of split pairs is $28.5$, and only about one word in $10^{10}$ has at most six (from the counts of \latest{research/edit-bound-545/modular_families.py}{modular\_families.py}). The bound $s(s+1)/2$ of \hyperref[prop:split]{Proposition~\ref*{prop:split}} is not attained by any proper word here, because $3$ divides $546$.

By (b), no known word extends to 546 with its letters kept. By (c), every
known word has an order in which the first $157$ letters use only five colours. This is the shape of \hyperref[fig:nested]{Figure~\ref*{fig:nested}}. Fredricksen and
Sweet \cite[p.~2]{FS00} study the same number for symmetric partitions and call it the e-depth. By (a), no known word is free of modular sums. Whether a proper word of length 545 with $\{182,364\}$ as its only split
pair exists is open; by \hyperref[cor:one]{Corollary~\ref*{cor:one}} all $144$ of its dilates would be proper.

\paragraph{Locked positions.} Many positions of a known word cannot change on their own. Start from a set of
positions with fixed colours, and remove a position when it could take another colour without creating a sum in one colour among the
remaining fixed positions. Repeat until no position can be removed. We call the result a \emph{locked pattern}.
A word \emph{completes} a pattern when it agrees with the pattern at every fixed position, up to the names of the colours.
The \emph{family} of a pattern consists of its proper completions on $[545]$. A sequence of single-position changes
through proper colourings of $[545]$ preserves the pattern. At the first change of a fixed position, its new colour
would give a monochromatic sum with positions whose colours are still fixed.

\begin{computation}\label{comp:patterns}
The construction, started from the singleton positions in each of $3\,072$ published products of partitions
\textup{(\repo{research/independent-site-family/packing3072/README.md}{packing3072})}, gives $23$ patterns with $423$ to $449$ fixed positions.
For each pair of patterns, two positions fixed in both have the same colour in one pattern and different colours in the other.
Thus the families are disjoint even after renaming the colours, and each of the $\KnownWords$ known words belongs to exactly one.
Counting all proper completions of the $23$ patterns by
\repo{research/independent-site-family/packing3072/locked-check.py}{integer variable elimination} gives
\[
 712\,826\,054\,562\,792\,178\,056\,737\,849\,344\approx 7.1\cdot10^{29}.
\]
These are distinct partitions of $[545]$, including completions beyond the original products. Among all of them the largest number of split pairs is $59$ and the largest number of modular sums is $56$ (\latest{research/edit-bound-545/modular-families.md}{modular-families}).
For a proper word on $[545]$, agreement on a pattern's fixed sites through 131 under one colour renaming suffices for family membership.
There are $99$ to $118$ such sites per pattern. A finite check recovered the rest of each pattern by propagating
the Schur constraints through 545. It added a later fixed colour when all five alternatives gave contradictions
under propagation. The check used only the fixed sites through 131 as initial assignments.
\end{computation}

\subsection{One pattern for all families}\label{sec:onepattern}

Each of the $23$ patterns except pattern~4 contains a dilate of one single pattern and has at most $29$ further fixed positions (\hyperref[comp:mask]{Computation~\ref*{comp:mask}}). Let $K$ be the pattern of \hyperref[tab:K]{Table~\ref*{tab:K}}. It fixes $420$ positions with six colours and leaves $125$ free. It
comes from pattern~4: drop the seven fixed positions $3$, $63$, $67$, $86$, $105$, $151$ and $267$, and add the positions $182$, $202$, $441$ and $524$, which pattern~4 leaves free although
each has only one possible colour in its completions. We read $K$ on the residues modulo $546$. For a unit $u$, the dilate $D_uK$ fixes the position $i$ when $K$ fixes $ui$, with the same colour. A word
\emph{contains} $D_uK$ when it agrees with $D_uK$ at every fixed position, up to the names of the colours.
\hyperref[fig:common]{Figure~\ref*{fig:common}} shows the $23$ patterns before and after the dilation is undone.

\begin{table}[ht]
\centering\small
\WordK
\caption{The common pattern $K$ of the 23 families. A grey box is a free position.}
\label{tab:K}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics{common}
\caption{The $23$ families have one pattern in common. Each row is the pattern of one family, a coloured stripe for each fixed position and white for each free one. (a) In their own orders the patterns look unrelated. (b) The same patterns after the multiplier in the name is undone. All rows now
show the same picture, and the bottom row is what they share, the pattern $K$. The colours are matched to those of $K$, and all rows of (b) are drawn in one further common order that gathers a colour in the middle. The rows of (b) differ only at positions that are free in $K$, except that Dilate~1 leaves four positions of $K$ free, although their colours are
forced. The dots show which pair each pattern splits: $\{257,289\}$ or $\{267,279\}$ in the order of $K$.}
\label{fig:common}
\end{figure}

\begin{leantheorem}[\latestlean{SingleMask545}{SingleMask.inPatterns\_iff\_match}, \latestlean{SingleMask545}{SingleMask.unique\_match}]\label{thm:mask}
Let $w$ be a proper word of length 545.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $w$ lies in one of the $23$ families, then $w$ contains $D_uK$ for exactly one unit $u$ modulo $546$, and with exactly one matching of the colours. This $u$ is one of $20$ units (\latestlean{SingleMask545}{SingleMask.Matches.recognize}).
\item If $w$ contains $D_uK$ for some unit $u$, then $w$ lies in one of the $23$ families.
\item No proper six-colouring of $[546]$ contains $D_uK$ for any unit $u$ (\latestlean{SingleMask545}{SingleMask.avoid\_of\_546}).
\end{enumerate}
\end{leantheorem}

So a single test with $420$ positions and $144$ units decides whether a proper word of length 545 belongs to the known families, without a list of the families. By the same Lean theorem, $D_uK$ has no proper completion on $[545]$ for the other $124$ units. Seventeen units belong to one family each. The other three, $85$, $493$ and $205$, belong to the
pairs 1 and 2, 7 and 19, and 10 and 16. These are the pairs at distance $4$, so the $20$ units correspond to the $20$ groups of \hyperref[comp:groups]{Computation~\ref*{comp:groups}}.

\begin{computation}\label{comp:mask}
For each of the $22$ patterns other than pattern~4, all $420$ fixed positions of $D_uK$, with the unit $u$ of its family, are fixed positions of the pattern, with matching colours. The pattern fixes $18$ to $29$ further positions.
Conversely, in the order of $K$, the positions that all $22$ patterns fix with the same colour are exactly the $420$ fixed positions of $K$. The only other position that all of them fix is $364$, and there two different colours occur.
No two fixed positions of $K$ form a split pair. For the $21$ patterns that split a second pair $\{p,546-p\}$, the residue $up$ is $\pm257$ in ten cases and $\pm267$ in the other eleven.
\end{computation}

\paragraph{Names of the families.} We name each family after the dilate of $K$ that its words contain. For $17$ of the $20$ units there is one family, and we call it \emph{Dilate~$u$}. For $u=85$, $205$ and $493$ there are two. In the order of $K$, the pattern of one splits
$\{257,289\}$ and that of the other $\{267,279\}$, and we call them \emph{Dilate~$u$, pair~257} and \emph{Dilate~$u$, pair~267}. So the name says how to find the common part of a family: the colour of $i$ is the colour that $K$ gives to $ui$.

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}\FamilyTable
\caption{The 23 families. \emph{Fixed} counts the fixed positions of the pattern, \emph{known words} our verified words in the family, and \emph{size}
all partitions in the family, in units of $10^{27}$. The numbers follow the first occurrence of each pattern in the output of
\repo{research/edit-bound-545/scan.py}{scan.py}.}
\label{tab:family-names}
\end{table}

\begin{corollary}\label{cor:mask}
Let $f$ be a proper six-colouring of $[546]$ and $u$ a unit modulo $546$. For every matching of the colours, $f$ differs from $D_uK$ in at least $49$ of its $420$ fixed positions. For $u=1$
the number is at least $53$.
\end{corollary}
\begin{proof}
Let $a$ be the colour of $D_uK$ matched with $f(546)$, and call $\{x,546-x\}$ an $a$-pair when $D_uK$ fixes both members in colour $a$. In each $a$-pair $f$ differs from $D_uK$ in at least one member, since $x+(546-x)=546$. Multiplication by a unit
permutes the pairs, so there are as many $a$-pairs as in $K$: $32$, $40$, $35$, $26$, $41$ or $33$ for the colours $1$ to $6$.

Now take one $a$-pair. For one of its members, $x$, the colour of $f$ is matched with some $b\ne a$. Let $D_uK$ fix $y$ and $z$ in colour $b$, where one of $x$, $y$, $z$ is the sum of the other two and $y=z$ is allowed, or let $y=z=2x$. Then $f$ differs from $D_uK$ at
$y$ or at $z$. Disjoint sets $\{y,z\}$ of this kind give different positions, and these have colour $b$ in $D_uK$, so they are not in an $a$-pair.

Suppose that $f$ differs from $D_uK$ in at most $48$ fixed positions. The $a$-pairs use up a part of the $48$, and the rest is divided among the other five colours. There are $144\cdot6=864$ cases for the unit and the colour $a$. In $422$ of them a direct count of forced changes already gives at least $49$. In the other $442$ a program went through all such divisions.
For each division, the changes that the $a$-pairs force in the colours $b$, the positions that can then only have one or two colours, and the pairs about $546$ that must then be split lead to a contradiction. So the number is at least $49$. The written argument and the program are in the folder
\texttt{paper/common49} of the repository of this paper. A second program, written separately and not public, repeated the check for the last $12\,872$ divisions.

For $u=1$ let $w$ be a word of family~4, which contains $K$. By \hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}}, $f$ differs from $w$ in at least $60$ fixed positions of the pattern. Of these positions $7$ are not fixed
in $K$, and at the others $w$ agrees with $K$. This leaves $53$.
\end{proof}

\hyperref[thm:mask]{Theorem~\ref*{thm:mask}} describes the known families. It does not say that every proper word of length 545 contains a dilate of $K$.

\subsection{The families in detail}

\begin{figure}[p]
\centering
\includegraphics{family-paintings}
\caption{One proper 545-colouring from each family, displayed after dilation by the indicated unit $u$ modulo 546 and a colour renaming that aligns it with the search word in \hyperref[fig:nested]{Figure~\ref*{fig:nested}}. Each colour has a lane. The ticks mark the endpoints of the split pairs about 546. The unit $u$ here aligns a word with the search word and differs from the unit in the name of its family.}
\label{fig:family-paintings}
\end{figure}

\hyperref[fig:patterns]{Figure~\ref*{fig:patterns}} overlays the $23$ patterns in the site order of \hyperref[fig:nested]{Figure~\ref*{fig:nested}}.
In these coordinates each pattern disagrees with our search word at no more than $10$ of its fixed
positions. Of the $2\,319$ free positions in the $23$ rows, $1\,745$ lie between 158 and 388, the range of the middle block. So all known words of length
545 share this broad shape across the $23$ families. In their original site orders, the words of E\c{s}er and Goyal and our word
complete patterns 11, 2 and 15, respectively.

\begin{figure}[ht]
\centering
\includegraphics{patterns}
\caption{Top: the 23 locked patterns after dilation and colour renaming. Each lane shows sites fixed to its colour, with stronger shading where more patterns fix that colour. The middle bars count the patterns leaving each site free. The bottom lanes show the colours allowed by one product of partitions in the same site order. Pale marks show sites with a single allowed colour, and strong marks show sites with a choice.}
\label{fig:patterns}
\end{figure}

\paragraph{What a pattern says.} The fixed positions of a pattern have the stated colours in every completion, after one renaming of the colours. The pattern
says nothing by itself about the free positions. Their colours still have to make the word proper, so they are not independent choices. A picture in
\hyperref[fig:family-paintings]{Figure~\ref*{fig:family-paintings}} shows one member, and its features need not hold for the whole family. The families are sets of completions, but each of them is also
connected.

\begin{leantheorem}[\latestlean{SafeOrderCheck545}{SafeCheck.renamed\_component}, \latestlean{SafeOrderCheck545}{SafeCheck.diameter}, \latestlean{DistinctComponents545}{distinct\_components}]\label{thm:components}
\textup{(a)} Any two words of one family are joined, up to the names of the colours, by a sequence of at most $243$ changes of single letters in which every word is proper on $[545]$. \textup{(b)} No such sequence leads out of a family. In particular it never joins two of the $23$ families.
\end{leantheorem}

So under changes of single letters the families are $23$ separate components of the graph of all proper words of length 545, when words that differ only in the names of the colours are identified. If the names are kept, each family gives $6!=720$ components,
because every pattern fixes positions of all six colours and no change of a single letter can alter a fixed position. Whether there are other components is open.

To find the family of a proper word of length 545, compare it with each pattern at the fixed positions. All positions with one colour of the pattern
must have one colour in the word, and different colours of the pattern different colours in the word. At most one pattern passes. A shorter word can pass this test at all its positions and still have no
completion of length 545. The families are not closed under dilation: a proper dilate of a word in one family can lie in another.

\begin{computation}\label{comp:common}
In the original order of the positions, all $23$ patterns fix the $20$ positions
\[2,16,20,39,69,88,91,99,117,135,195,219,261,327,351,429,455,507,526,544.\]
Each of the pairs $\{x,546-x\}$ with $x=2,20,39,91,117,195$ is matched in every pattern. The positions $39$, $117$ and $195$ have three different colours, and $2$ and $91$ have different colours.
All other relations of this kind that hold among the $20$ positions in every pattern follow from these.
\end{computation}

These are properties of the known families. They are not proved for every proper word of length 545.

\paragraph{Split pairs of a family.} The fixed positions of pattern~4 split no pair, and those of pattern~3 only $\{182,364\}$. In each of the other $21$ patterns they split
$\{182,364\}$ and exactly one further pair $\{p,546-p\}$, with $p$ as in \hyperref[tab:families]{Table~\ref*{tab:families}}. The $21$ values of $p$ are different odd numbers from $183$ to $263$. So every word in one of these families splits at least
these two pairs, and any further split pair contains a free position.

\paragraph{How the families are related.} For two patterns, take the positions fixed in both and rename the colours of one so that the number of disagreements is least. This number is a lower bound for the
number of letters in which a word of one family differs from a word of the other, for every renaming. We do not claim that it is attained. It is $4$ for three pairs of patterns:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Patterns & Families & Positions of the disagreements\\
\midrule
1 and 2 & Dilate 85, pairs 267 and 257 & $112$, $215$, $261$, $364$\\
7 and 19 & Dilate 493, pairs 257 and 267 & $45$, $56$, $263$, $364$\\
10 and 16 & Dilate 205, pairs 257 and 267 & $15$, $140$, $209$, $364$\\
\bottomrule
\end{tabular}
\end{center}
For every other pair it is at least $213$.

\begin{computation}\label{comp:groups}
For each of these three pairs there is a locked pattern, with $422$, $422$ and $423$ fixed positions, whose proper completions are exactly the words of the two families. With the other $17$ patterns
this gives $20$ patterns with the same completions as the $23$. Let $P$ be one of the $20$, with any naming of its colours. A proper word of length 545 that differs from $P$ in at
most $22$ of the fixed positions of $P$ agrees with $P$ at all of them.
\end{computation}

So a sequence of proper words of length 545 in which each step changes at most $22$ letters, and which starts in one of the $20$ groups, stays within it. A proper word outside the $23$ families differs from each of the $20$ patterns
in at least $23$ fixed positions. The programs for \hyperref[comp:groups]{Computation~\ref*{comp:groups}} are not public.

\begin{table}[p]
\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}\FamilyDescriptions
\caption{Descriptions of the 23 families. \emph{Split} gives the smaller members of the split pairs that the pattern fixes, the second pair first. \emph{To 131} counts the fixed positions up to $131$. \emph{Closest} is the pattern with the fewest disagreements,
with their number and, in parentheses, the number of positions fixed in both. \hyperref[tab:family-names]{Table~\ref*{tab:family-names}} has the other counts.}
\label{tab:families}
\end{table}

\paragraph{The families one by one.} \hyperref[tab:families]{Table~\ref*{tab:families}} describes each family. For the remark on family~23, fix only the letters of a pattern up to position $158$. For patterns 1 to 22 the six choices for the
colour of $286$ then suffice to show, by forced letters alone, that no completion extends to 546. For pattern~23 the six choices for the colour of $103$ are needed as well. This check is not public either.
\hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}} proves more.

\paragraph{The earlier records.} The words of length 536, 537 and 538 in \hyperref[tab:records]{Table~\ref*{tab:records}} do not begin a word of the known families. Each already conflicts with every pattern within its first
nine letters, for every renaming. They also do not begin any longer word, because each colour is blocked at the next position. One blocking pair for each colour, in the order of first use, is:
\begin{center}\small
\begin{tabular}{@{}rrl@{}}
\toprule
Length & Next & Smaller members of the blocking pairs\\
\midrule
536 & 537 & $1$, $2$, $3$, $4$, $6$, $7$\\
537 & 538 & $1$, $2$, $3$, $4$, $38$, $151$\\
538 & 539 & $1$, $2$, $4$, $5$, $6$, $145$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The smallest and the largest family.} Dilate~319 (number 23) contains
\[
 801\,642\,996\,280\,401\,078\,937\,190\,400\approx8.0\cdot10^{26}
\]
partitions of $[545]$. It is the smallest of the 23 families, with about $0.1\,\%$ of their partitions. It also holds $\KnownOurs$ of the known words, more than any other family,
which reflects where our searches looked. The largest family, Dilate~277 (number 3), contains about $2.0\cdot10^{29}$ partitions.

\paragraph{Products.} The lower part of \hyperref[fig:patterns]{Figure~\ref*{fig:patterns}} is a compact certificate for a
large family. It gives each position a list of allowed colours, such that for all $x\le y$ with $x+y\le545$ the lists of $x$, $y$ and
$x+y$ have no common colour. So any choice from the lists is proper. There are $455$ positions
with one colour, $88$ with two and two with three.

\begin{computation}\label{comp:box}
This product \textup{(\repo{research/independent-site-family/box.txt}{box.txt})} contains
$9\cdot2^{88}\approx2.8\cdot10^{27}$ proper words of length 545, distinct up to the names of the colours.
\end{computation}

\begin{leantheorem}[\lean{Stronger545}{Stronger545.many\_partitions}]\label{thm:many}
There are at least $11117\cdot2^{83}\approx1.1\cdot10^{29}$ partitions of $[545]$ into six sum-free sets.
\end{leantheorem}

\paragraph{Modular and palindromic Schur numbers.} Let $S_{\mathrm{mod}}(k)$ be the largest $n$ such that the nonzero residues modulo $n+1$ have a
$k$-colouring without a modular sum, and $S_{\mathrm{pd}}(k)$ the largest $n$ such that $[n]$ has a proper $k$-colouring in which no pair about $n+1$ is
split, except $\{m,2m\}$ when $n+1=3m$. Then $S_{\mathrm{pd}}(k)\le S_{\mathrm{mod}}(k)\le S(k)$. Heule \cite{Heu18} notes that the three numbers are equal for $k\le5$ and that Abbott and Wang \cite{AW77}
conjectured $S_{\mathrm{mod}}(k)=S(k)$ for all $k$, and asks whether all three are always equal. The exception $\{m,2m\}$ is needed: when $3$ divides $n+1$, no proper colouring of $[n]$ is an exact mirror, because $m+m=2m$. Ya\c{s}ayan \cite{Yas26} uses this to exclude exact mirrors of length $539$. Korsky's lower bound holds for $S_{\mathrm{mod}}(k)$ as well \cite{Kor26}.

For six colours the known lower bounds now differ. The first $269$ letters of the word $W$ of \hyperref[tab:W]{Table~\ref*{tab:W}}, followed by their reflection, give a mirror
about $539$ without modular sums. So $S_{\mathrm{mod}}(6)\ge S_{\mathrm{pd}}(6)\ge538$, and we know no better bound for these two numbers.

\begin{leantheorem}[\latestlean{ModularRoutes545}{ModularRoutes.classify}, \latestlean{ModularRoutes545}{ModularRoutes.Occurs.split}]\label{thm:mod}
Let $w$ be a proper word of length 545 in one of the $23$ families. Then $w$ has a modular sum $\{546-p,546-p\}$ about $546$ for which the pair $\{p,546-p\}$ is split, and a modular sum of which one member is $364$. Here $p$ is as follows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the pattern splits a second pair, $p$ is its smaller member, the first number in the column \emph{Split} of \hyperref[tab:families]{Table~\ref*{tab:families}}, and $\{p,364\}$ is a modular sum.
\item In the family Dilate~277, $p=269$.
\item In the family Dilate~1, $p=257$ or $p=267$. Both cases occur, and no modular sum is common to all words of this family.
\end{enumerate}
\end{leantheorem}

The last two statements are \latestlean{ModularRouteWitnesses545}{routeTable\_exact} and
\latestlean{ModularRouteWitnesses545}{pattern4\_no\_common\_sum}. So no word of the families is free of modular sums, and none has $\{182,364\}$ as its only split pair. Our earlier check with a SAT solver gave the same two conclusions.
In the order of $K$ the pair $\{p,546-p\}$ is $\{257,289\}$ or $\{267,279\}$, so every word of the $23$ families splits at least one of these two pairs there.
If $S_{\mathrm{mod}}(6)=S(6)$, then there is a word of length at least 545 outside the $23$ families.

\paragraph{Comparison with five colours.} Heule counted $2\,447\,113\,088$ proper five-colourings of $[160]$, up to the names of the colours \cite{Heu18}. They have a similar
structure, which is known more completely.

\begin{computation}\label{comp:five}
There are $66$ patterns on $[160]$ with $105$ to $108$ fixed positions such that no colouring completes two of them, even after renaming the colours, and
their proper completions number $2\,447\,113\,088$ in all. Each pattern is part of a different dilate of one pattern on the residues modulo $161$, which has $110$ fixed positions.
\end{computation}

The sum equals Heule's count. So if that count is right, every proper five-colouring of $[160]$ completes one of the $66$ patterns. Here $66=\varphi(161)/2$, one
pattern for each pair of units $\pm u$. The sizes of the families lie between $27\,243\,264$ and $74\,206\,720$. At 545 the pattern $K$ plays a
similar part, with differences. Only $20$ of its $144$ dilates extend to a proper word. The $23$ patterns are not parts of dilates of one larger pattern. By a finite check,
$K$ and $D_rK$ agree at their common fixed positions, up to the names of the colours, only for $r=\pm1$. So patterns 1 and 2, which contain the same dilate of $K$, would have to agree with each other directly or after a reflection, and they do neither.
And no count shows that the $23$ families contain every word.

\section{The frontier at 546}\label{sec:frontier}

A proper word of length $n\ge546$ has a proper prefix of length 546. So $S(6)=545$ if no proper
six-colouring of $[546]$ exists, and otherwise $S(6)\ge546$. This section gives the state of that question in the repository
\cite{SNR} on 21~December 2026, with \hyperref[thm:small]{Theorem~\ref*{thm:small}} added there on 23~December and the results on $26$ terminal positions below, up to the number $1\,607$, on 25~December and up to $1\,098$ on 29~December, and in E\c{s}er's fork of it at the later commit \texttt{cb4dd66a}, which is not merged into the repository.

\subsection{Bounds}

Let $R_k(3)$ be the least $N$ such that every colouring of the edges of the complete graph
$K_N$ with $k$ colours has a triangle in one colour. Then $S(k)\le R_k(3)-2$, and
$R_{k+1}(3)\le(k+1)(R_k(3)-1)+2$ \cite{FS00,ER21,Rad26}. From $R_4(3)\le62$ \cite{FKR04} this gives
$R_5(3)\le307$, $R_6(3)\le1838$ and
\[
  545\le S(6)\le1836,
\]
where the upper bound is the published one \cite{ER21}. The bounds $R_4(3)\le62$ and $S(6)\le1836$ are also proved in Lean, without external certificates, in the folder
\href{https://github.com/mysticflounder/schur-538/tree/14666b32e8bf875ec7f49af844b12f3b3ae9e78a/lean-upper-bound}{\texttt{lean-upper-bound}} of the repository of this paper. Smaller upper bounds depend on improvements of the bound for $R_4(3)$. Tatarevic's preprint
\cite{Tat26} proves $R_4(3)\le60$ with a large computation, which we have not audited. If it holds, then
$S(6)\le1776$ \cite[Remark~2.3]{Mas26}. The first version of Tatarevic's preprint had the weaker $R_4(3)\le61$, from which the recursion gives
$R_5(3)\le302$ and $S(6)\le1806$. The bound
\[
  S(k)\le 2k\Bigl\lfloor\frac{r-1}{2}\Bigr\rfloor+1\qquad\text{when }R_{k-1}(3)\le r
\]
gives $S(6)\le1801$ in that case. For even $r$ its argument is that of Wan \cite[Lemma~3.1]{Wan97}. The implications that lead to 1776 and to 1801 are proved in
Lean, in the file \lean{SchurBound}{SchurBound.lean}.

The gap between 545 and 1836 is wide, and the methods behind the two ends are unrelated. The upper bounds come from triangles in edge
colourings, and none of them uses the arithmetic of 546. The rest of this section is about the lower end.

\subsection{What a word of length 546 must satisfy}

Let $c$ be a proper six-colouring of $[546]$. We call the colour of 546 the \emph{terminal}
colour. Split pairs are taken about 546, so there are at most 272 of them. By Lemmas~\ref{lem:three} and~\ref{lem:block}:
\begin{itemize}
\item the pair $\{182,364\}$ is split;
\item every position below 546 with the terminal colour lies in a split pair.
\end{itemize}
In particular a near-mirror needs many split pairs or a rare terminal colour. The following results exclude
the cases with few split pairs.

\begin{leantheorem}[E\c{s}er, \fork{research/four-mixed-computation/lean/ClassicalSchur/ThreeSplitFour.lean}{ThreeSplit.four\_le\_mixedLabels}]\label{thm:four}
Every proper six-colouring of $[546]$ has at least four split pairs.
\end{leantheorem}

This theorem assumes no bound for $S(5)$ and no Ramsey bound. We built it at the commit \texttt{cb4dd66a}: Lean~4.37.0 accepts the proof, and it uses only the three standard axioms of Lean. The proof colours the edges of a cyclic graph on
$546$ vertices by the letters and bounds the neighbourhoods of a vertex. It builds on lemmas of the author and improves the author's theorem \lean{TwoExceptionBridge}{three\_le\_mixedLabels}, which gives three split pairs.

\begin{leantheorem}[\lean{FourSplitClosure}{five\_le\_mixedLabels\_of\_noFive}]\label{thm:five}
If $S(5)\le160$, then every proper six-colouring of $[546]$ has at least five split pairs.
\end{leantheorem}

The hypothesis $S(5)\le160$ is Heule's theorem \cite{Heu18}. Its proof is a very large computer proof that has not
been replayed in Lean, so it appears there as a hypothesis. The author first reduced the possible sets of four split pairs to 21, and to 18 under
the extra hypothesis $R_5(3)\le307$. E\c{s}er proved the reduction to 18 from $S(5)\le160$ alone, excluded 15 of the 18 sets, and combined all
cases in \hyperref[thm:five]{Theorem~\ref*{thm:five}}. The other three sets were excluded by the author. In the same file E\c{s}er proves that $S(6)=545$ follows from $S(5)\le160$ and two
exclusions, without any Ramsey bound: of words with exactly five split pairs, and of words with 6 to 272 (\lean{FourSplitClosure}{schurNumber\_six\_of\_two\_rows}).

\begin{computation}[E\c{s}er, \fork{research/four-mixed-computation/README.md}{four-mixed-computation}]\label{comp:fourfree}
No proper six-colouring of $[546]$ has exactly four split pairs. With \hyperref[thm:four]{Theorem~\ref*{thm:four}} this gives at least five split pairs without a bound for $S(5)$.
\end{computation}

This calculation combines Lean lemmas with searches in C++ and Python, and has no complete proof in Lean. E\c{s}er reports the same output from two compilers. We repeated the searches with E\c{s}er's programs, compiled with GCC. The counts and checksums agree with the published ones, and E\c{s}er's
second set of programs, which builds the lists of cases in another way, gave the same lists. All these runs use the same graph solver. We have not audited the solver or the reduction to
the searches, and of the Lean lemmas we built only those behind \hyperref[thm:four]{Theorem~\ref*{thm:four}}.

\begin{computation}[E\c{s}er, \repo{research/five-splits-546/README.md}{five-splits-546}]\label{comp:six}
Assume $S(5)\le160$ and the reduction in E\c{s}er's \href{https://github.com/Hephaestus-Zero/schur-numbers-research/tree/164eb8b51208766d977239b4d5362db397e995bb/research/schur-546}{full calculation}. Then no proper six-colouring of $[546]$ has exactly
five split pairs. The calculation excludes $7\,871$ sets of split pairs with $43\,255$ choices for the positions of the terminal colour.
\end{computation}

The repository contains one worked example. The full calculation is in E\c{s}er's fork of the repository, at commit \texttt{164eb8b5}. A review in the repository repeated the
numerical part and found no disagreement, but the reduction has not been audited in full. In Lean the result is conditional. The theorem
\lean{Threshold162Closure}{six\_le\_mixedLabels\_of\_schurNumber} derives at least six split pairs from $S(5)\le160$ and two graph certificates (the Lean theorem assumes only the weaker bound $S(5)\le161$), and these certificates are not
proved in Lean. The calculations behind these certificates, and the author's earlier calculation of at least four split pairs without a bound for $S(5)$
(\repo{research/five-split-strengthening/README.md}{five-split-strengthening}), use E\c{s}er's graph checkers and E\c{s}er's argument that every triangle in one colour contains two split steps. \hyperref[tab:cases]{Table~\ref*{tab:cases}} and \hyperref[fig:frontier]{Figure~\ref*{fig:frontier}} summarize the cases.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{5pt}\begin{tabular}{@{}llll@{}}
\toprule
Split pairs & Status & Assumes & Source\\
\midrule
0 to 3 & excluded, Lean & nothing & \hyperref[thm:four]{Theorem~\ref*{thm:four}}, E\c{s}er (0 to 2 also McKenna)\\
4 & excluded by computation, audit open & nothing & \hyperref[comp:fourfree]{Computation~\ref*{comp:fourfree}}, E\c{s}er\\
4, outside 18 sets & excluded, Lean & $S(5)\le160$ & McKenna (to 21 sets), E\c{s}er (to 18)\\
4, one of the 18 sets & excluded, Lean & $S(5)\le160$ & E\c{s}er (15 sets), McKenna (3 sets)\\
5 & excluded by computation, audit open & $S(5)\le160$ & \hyperref[comp:six]{Computation~\ref*{comp:six}}, E\c{s}er\\
6 to 272 & open & & \\
\bottomrule
\end{tabular}
\caption{Six-colourings of $[546]$ by the number of split pairs about 546.}
\label{tab:cases}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics{frontier}
\caption{Top: the possible numbers of split pairs of a six-colouring of $[546]$, and what is known about each. The axis stops at 54;
the open range continues to 272. Bottom, for comparison: the split pairs of the known words of length 545.}
\label{fig:frontier}
\end{figure}

\paragraph{Deficient labels.} A further result of E\c{s}er applies to any number of split pairs. For $1\le d\le90$, call $d$ \emph{deficient} when no two of the positions $d$, $d+182$, $d+364$ lie in matched pairs of the same colour. A deficient $d$ need not come from a split pair,
since the three positions can lie in matched pairs of three colours.

\begin{computation}[E\c{s}er, \fork{research/twenty-deficiencies/README.md}{twenty-deficiencies}]\label{comp:deficient}
Let $c$ be a proper six-colouring of $[546]$ in which neither $182$ nor $364$ has the terminal colour. Then at least $22$ of the numbers $1,\dots,90$ are deficient.
\end{computation}

E\c{s}er derives this in Lean from two finite statements, which were checked by programs outside Lean. We have not built this part or repeated the searches. The case in which $182$ or $364$ has the terminal colour is not covered.

Two further restrictions concern the sets themselves. For $1\le d\le12$, at least five of the six colours occur among $d,2d,\dots,45d$. Otherwise $i\mapsto c(di)$ would be a proper colouring of $[45]$ with four colours, but $S(4)=44$.

\begin{leantheorem}[\lean{DFSTPort/TerminalBridge}{colour\_card\_le\_219}]\label{thm:sets}
Let $c$ be a proper six-colouring of $[546]$. If $S(5)\le160$, then each colour occurs at most $219$ times, and each colour other than the terminal one at most $218$ times.
\end{leantheorem}

The bound 218 is the theorem \lean{DFSTPort/TerminalBridge}{colour\_card\_le\_218\_of\_ne\_terminal} in the same file.

A different reduction changes the word instead of counting its split pairs. Give the terminal colour to further positions for as long
as the word stays proper, and then order the other colours in a similar way.

\begin{leantheorem}[\lean{TerminalClosure546}{normalized}]\label{thm:normal}
If $[546]$ has a proper six-colouring $c$, then it has one, $d$, with the same colour at 546, in which every position that has the terminal
colour in $c$ keeps it, in which the terminal colour occurs at least $25$ times, and which has at least $24$ split pairs.
\end{leantheorem}

This does not say that $c$ itself has 24 split pairs. It says that a search for 546 may restrict itself to words with at least 24. Call a word \emph{normalized} if it
is the result of this process, with the other colours in a fixed order. In Lean, $S(6)=545$ follows from
two exclusions of normalized words, without $S(5)$ and without any Ramsey number
(\lean{TerminalTwo546}{schurNumber\_six\_of\_two}): one for words with at least $26$ positions of the terminal
colour and at least $25$ split pairs, and one for words with exactly $25$ such positions and at least $24$ split pairs, under the assumption that every
proper six-colouring of $[546]$ has exactly $25$ terminal positions and satisfies a rigidity condition. The second is now proved.

\begin{leantheorem}[\newlean{TerminalNoSmall546}{no\_maximal\_card\_25}, \newlean{TerminalNoSmall546}{noMaximal25}]\label{thm:small}
\textup{(a)} No inclusion-maximal sum-free subset of $[546]$ that contains $546$ has exactly $25$ elements.
\textup{(b)} No normalized proper six-colouring of $[546]$ has exactly $25$ positions of the terminal colour.
\end{leantheorem}

The proof uses neither the assumption nor the number of split pairs. Both parts come from \texttt{noMaximal25}, which is about one set of 25 integers, in (b) the positions of the terminal colour, and rests on a finite
certificate that the Lean kernel checks. Lemmas on normalized words, also in Lean, then give (b). A word with $k$ terminal positions has at least $k-1$ split pairs, so with \hyperref[thm:normal]{Theorem~\ref*{thm:normal}} a search for 546 may restrict itself to
normalized words with at least $26$ terminal positions and at least $25$ split pairs. $S(6)=545$ now follows from the exclusion of these words alone (\newlean{TerminalNoSmall546}{schurNumber\_six\_of\_large}). That exclusion is open.

The next case is a terminal colour with exactly $26$ positions. In a normalized word these form an inclusion-maximal sum-free subset of $[546]$ (\latestlean{TerminalK26Coverage}{saturated\_terminal\_maximal}). Such a set with $26$ elements, one of them $546$, has at least one and at most $14$ elements from $274$ to $545$
(\latestlean{TerminalHigh546}{high\_of\_maximal}, \latestlean{Upper26Result}{high\_at\_most\_fourteen}), at least $11$ below $273$ (\latestlean{Upper26Result}{low\_at\_least\_eleven}) and at least seven odd elements (\latestlean{Upper26Parity}{odd\_count\_of\_maximal}).
Sort these sets by the number of elements from $274$ to $545$ and by the numbers of odd elements below and above $273$. The bounds leave $1\,617$ combinations, and Lean
excludes ten of these (\latest{research/obstruction-closure-matrix/k26-certificates/README.md}{k26-certificates}). The other $1\,607$ remain. In such a set every position outside it is a sum, a difference or a half of members, so the set needs enough members of each kind to reach all positions.
Counting even and odd positions in the two halves in this way leaves $1\,110$ combinations. A separate argument excludes the $12$ of these that have exactly $19$ odd elements, which leaves $1\,098$. This bound is proved in Lean too (\newestlean{TerminalK26Profiles}{maximal1098}, \newestlean{TerminalK26Profiles/ClassicalCase}{maximal\_excludes\_19\_split}). Finer counts, among them counts by intervals and by residues, leave $992$; these rest on programs outside Lean. The programs for $992$ are not public. We do not know whether any of the $992$ occurs, so this case is open too.

If no proper word of length 546 has more than $26$ terminal positions, then every such word has $25$ or $26$, and at least $24$ split pairs (\newestlean{TerminalThree546}{of\_max26}). The reason is that every sum-free set of $24$ positions that contains $546$ has room for three more
at once, all below $273$ or all above it (\newestlean{TerminalThree546}{three}). So a proper word with at most $24$ terminal positions can be changed into one with $27$. The proof counts how often each position can be reached and ends in a finite certificate with $511$ nodes, which the Lean kernel checks.

If $K_{\max}$ is between $27$ and $32$, some word with $K_{\max}$ terminal positions has many positions that are hard to recolour. Choose, among these words, one with the largest sum of terminal positions. Call a terminal position $x<546$ \emph{exchangeable} if the terminal class stays
sum-free when $x$ is replaced by one larger position or by two positions. Then no other colour can take $x$: otherwise the exchange would give a proper word with more terminal positions or a larger sum. This holds for the colours of the word itself and, after the exchange, for every colouring of the remaining positions
with five sum-free classes (\newestlean{TerminalExchangeWords546}{blocked\_sites}). At least $18$, $16$, $14$, $12$, $9$ or $2$ positions are exchangeable for $K_{\max}=27,\dots,32$ (\newestlean{TerminalExchangeWords546}{loose\_card}). The proof counts how often each position from $274$ to $545$ can be reached, by all
terminal positions and by the exchangeable ones, and the Lean kernel checks six finite certificates with $748\,669$ steps in total. This excludes none of these values of $K_{\max}$.

A word with few split pairs leads to a word with many terminal positions. Each terminal position below 546 lies in a split pair of its own, so there are at most as many of them as split pairs. If there are at most four, then many of the positions from $274$ to $545$ can take
the terminal colour at the same time, and this gives a proper word with at least $75$ terminal positions (\newestlean{TerminalFewSites546}{of\_few\_sites}). Such positions can be chosen together if no two of them differ by a terminal position. Choosing them by their residues modulo a suitable $m\le150$ gives enough of them, and the Lean kernel checks
in $469\,738$ steps that a suitable $m$ always exists. For at most six split pairs an elementary count gives at least $46$ terminal positions (\newestlean{TerminalSixSplits546}{of\_six\_splits}). With more computation the bound for six is $75$ as well, but this is not proved in Lean: for five or six terminal positions below 546 the finite check is much larger, and $554\,086$ sets
need their own choice of positions (\newest{research/obstruction-closure-matrix/small-certificate/rotations/README.md}{rotations}).

\subsection{The known words do not lead to 546}

\begin{leantheorem}[\lean{LockedDistance545}{fixed\_distance}]\label{thm:sixty}
Let $w$ complete one of the $23$ patterns of \hyperref[comp:patterns]{Computation~\ref*{comp:patterns}}, and let $f$ be a proper six-colouring of $[546]$.
Then $w$ and $f$ differ in at least $60$ of the fixed positions of the pattern, for every way of matching the names of the colours.
\end{leantheorem}

\begin{leantheorem}[\lean{EarlyPins545}{InPatterns.prefix\_changes}]\label{thm:hundred}
In the situation of \hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}}, at least $1$, $2$, $3$, $4$ and $5$ of these differences are at positions up to
$100$, $178$, $210$, $255$ and $272$.
\end{leantheorem}

So no word of length 546 agrees with one of the patterns at all of its fixed positions up to 100.

The first result of this kind is E\c{s}er's \cite[Theorem~2]{Ese26}: a proper six-colouring of $[546]$ differs in at least 50 of the first 539 positions
from the first 539 letters of E\c{s}er's word, and from every proper colouring of $[539]$ that can be reached from them by changes of single letters
with a proper colouring after each change. \hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}}
covers all $23$ families, and so every known word. Dilation does not help
either: a proper dilate of a word in the families is again in the families
(\lean{UnitImages545}{inPatterns\_unitImage}). Whether 60 can be attained is open.

The distance comes from the blocking pairs. If $f(546)=a$, then in each of the matched pairs of colour $a$ at least one letter has to
change. In every known word each colour has at least $\KnownBlock$ such pairs, and each change at a locked position forces further ones.
The Lean proof of \hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}} follows these forced changes.

So the methods that gave 545 do not give 546 by small steps. The same structure has more than $10^{29}$ variants at 545 and none of them is
within 59 changes of a word of length 546.

\subsection{What is open}\label{sec:open}

\begin{conjecture}\label{conj:545}
$S(6)=545$.
\end{conjecture}

Since $S(6)\ge545$ is known (\hyperref[thm:545]{Theorem~\ref*{thm:545}}), the conjecture says that $[546]$ has no proper six-colouring. It is a statement about one finite set. One proper word of length 546 would refute it, and such a word can be checked at once.
We know no proof and no strong evidence. E\c{s}er leaves the value open \cite{Ese26}, and Reynaud conjectures $S(6)\ge566$ \cite{Rey26}, which contradicts \hyperref[conj:545]{Conjecture~\ref*{conj:545}}.

\paragraph{What the obstructions say so far.} Most of the work on the upper bound looks for conditions that a proper word $c$ of length 546 must satisfy. If they become contradictory, the conjecture is proved. \hyperref[tab:obstructions]{Table~\ref*{tab:obstructions}} collects them.
They come from three sides: the split pairs, the positions of the terminal colour, and the distance from the known words. Let $K_{\max}$ be the largest number of positions, 546 included, that the terminal colour has in any proper word of length 546.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{0.50\textwidth}p{0.27\textwidth}p{0.15\textwidth}@{}}
\toprule
If $c$ is a proper word of length 546, then & Basis & Source\\
\midrule
\multicolumn{3}{@{}l}{\emph{Split pairs}}\\
$c$ has at least four split pairs & Lean & \hyperref[thm:four]{Theorem~\ref*{thm:four}}\\
$c$ has at least five & Lean, with $S(5)\le160$ & \hyperref[thm:five]{Theorem~\ref*{thm:five}}\\
$c$ has at least six & computation, with $S(5)\le160$; audit open & \hyperref[comp:six]{Computation~\ref*{comp:six}}\\
at least $22$ of the numbers $1,\dots,90$ are deficient, if $182$ and $364$ do not have the terminal colour & Lean and computation & \hyperref[comp:deficient]{Computation~\ref*{comp:deficient}}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{The terminal colour}}\\
each colour has at most $219$ positions & Lean, with $S(5)\le160$ & \hyperref[thm:sets]{Theorem~\ref*{thm:sets}}\\
there is a normalized word with at least $26$ terminal positions and at least $25$ split pairs & Lean & \hyperref[thm:normal]{Theorem~\ref*{thm:normal}}, \hyperref[thm:small]{Theorem~\ref*{thm:small}}\\
if $c$ has at most four positions below 546 with the terminal colour, or at most four split pairs, then $K_{\max}\ge75$ & Lean & \newestlean{TerminalFewSites546}{of\_few\_sites}\\
if $c$ has at most six split pairs, then $K_{\max}\ge46$ & Lean & \newestlean{TerminalSixSplits546}{of\_six\_splits}\\
if $c$ has at most six split pairs, then $K_{\max}\ge75$ & proof with a computation & \newest{research/obstruction-closure-matrix/small-certificate/rotations/README.md}{rotations}\\
if $K_{\max}=26$, then every proper word of length 546 has $25$ or $26$ terminal positions and at least $24$ split pairs & Lean & \newestlean{TerminalThree546}{of\_max26}\\
if $K_{\max}=26$, then a terminal class with $26$ positions has one of $992$ combinations of counts & computation; Lean for $1\,098$ & \newestlean{TerminalK26Profiles}{maximal1098}\\
if $K_{\max}=27$, $28$, $29$, $30$, $31$ or $32$, then in a suitable word at least $18$, $16$, $14$, $12$, $9$ or $2$ terminal positions are blocked in all other colours, even after certain exchanges & Lean & \newestlean{TerminalExchangeWords546}{blocked\_sites}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{The known words}}\\
$c$ differs from every word of the 23 families in at least $60$ positions & Lean & \hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}}\\
$c$ differs from every dilate of $K$ in at least $49$ fixed positions & proof with a computation & \hyperref[cor:mask]{Corollary~\ref*{cor:mask}}\\
the changes at the fixed positions of a pattern contain a set that must be made at once: no smaller nonempty part of it leaves a proper colouring of these positions & Lean & \newestlean{PinRepair}{PinRepair}\\
\bottomrule
\end{tabular}
\caption{Conditions on a proper six-colouring of $[546]$.}
\label{tab:obstructions}
\end{table}

We know no contradiction between these conditions, and each side has a gap. For the split pairs, the range from 6 to 272 is open. The rows with $K_{\max}\ge46$ and $K_{\max}\ge75$ show one way to reach it from below: a word with few split pairs would lead to another proper word with a large terminal class, so excluding large classes would also exclude few split pairs without a bound for $S(5)$.
For the terminal colour, work is in progress on $K_{\max}=26$, where $992$ combinations remain. For $27$ to $32$ we have only the blocked positions of the table, and for larger values only the upper bounds. The conditions on known words say nothing about a word with a different structure.

\paragraph{Reasons to believe it.}
\begin{itemize}
\item \emph{The smaller cases look alike.} All $273$ longest words for four colours are near-mirrors about $45=S(4)+1$, with at most six split pairs. If Heule's count is right, all longest words for five colours come from the dilates of one pattern modulo $161=S(5)+1$ (\hyperref[comp:five]{Computation~\ref*{comp:five}}).
The known words of length 545 have a structure of the same kind about 546: most of their pairs are matched, and all of them contain a dilate of one pattern $K$ (\hyperref[thm:mask]{Theorem~\ref*{thm:mask}}).
\item \emph{A conjecture of this kind was right for five colours.} Exoo found a word of length $160$ in 1994 \cite{Exo94}. From searches among symmetric partitions Fredricksen and Sweet conjectured in 2000 that $160$ is the largest length of such a partition, ``and perhaps'' that $S(5)=160$ \cite{FS00}. Heule proved $S(5)=160$ in 2017 \cite{Heu18}.
\item \emph{The known words are far from 546.} The 23 families have more than $10^{29}$ words, and each of them differs from every proper word of length 546 in at least $60$ positions (\hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}}).
\item \emph{The obstructions keep growing.} Every condition in \hyperref[tab:obstructions]{Table~\ref*{tab:obstructions}} is a restriction that a word of length 546 would have to satisfy, and several of them were strengthened in December 2026.
\item \emph{Searches stopped at 545.} In one recent series, each of $3\,168$ runs made its first word from a five-colouring that it found itself, continued from its own words, and was given no known word. Of these runs, $72$ reached length 545 and none went further.
The searches themselves saved $80$ different words of length 545, in $16$ of the $23$ families. With the images that the same runs formed afterwards there are $178$, in all $23$ families. All of them lie in the known families. The programs and records of these runs are not public.
\end{itemize}

\paragraph{Reasons to doubt it.}
\begin{itemize}
\item \emph{The record has moved recently.} The bound $536$ stood from 2000 to October 2026 and was then raised three times in less than two months (\hyperref[tab:records]{Table~\ref*{tab:records}}). A bound that no search has improved for years can still be far from the truth.
\item \emph{The searches are not independent of the known words.} Most of them started from the known families or used their structure. The series above works with near-mirrors, residues and dilations, and its method was designed after a study of known words of length 545. So it says little about words without such a structure.
\item \emph{The known words lack a property of the smaller cases.} For $k\le5$ some longest word has no modular sum, which is the statement $S_{\mathrm{mod}}(k)=S(k)$ of \hyperref[sec:landscape]{Section~\ref*{sec:landscape}}. Every word of the 23 families has a modular sum (\hyperref[thm:mod]{Theorem~\ref*{thm:mod}}).
So if \hyperref[conj:545]{Conjecture~\ref*{conj:545}} and the conjecture $S_{\mathrm{mod}}(6)=S(6)$ of Abbott and Wang are both true, there is a word of length 545 outside the 23 families.
\item \emph{The growth would slow down.} The quotients $S(k+1)/S(k)$ for $k=1,2,3,4$ are $4$, $3.25$, about $3.38$ and about $3.64$, and $545/160$ is about $3.41$. If the last quotient did not fall, $S(6)$ would be at least $582$. Four quotients are too few to support a conclusion. Reynaud's value $566$ also comes from extending a rule that fits the five known values.
\item \emph{The largest range is open.} Nothing excludes words of length 546 with many split pairs, and nothing in this paper excludes a second structure at 545 or a word of length 546 far from all known words.
\end{itemize}

\paragraph{What would prove it.} Two routes are reduced to a stated remainder. The first goes through the number of split pairs: with $S(5)\le160$, it remains to exclude words with exactly five split pairs, where the audit of \hyperref[comp:six]{Computation~\ref*{comp:six}} is open, and words with $6$ to $272$. The second needs no bound for $S(5)$: it remains to exclude the normalized words with at least $26$ positions of the terminal colour and at least $25$ split pairs (\hyperref[thm:small]{Theorem~\ref*{thm:small}}).
A third formulation uses only words of length 545. By \hyperref[lem:block]{Lemma~\ref*{lem:block}}, \hyperref[conj:545]{Conjecture~\ref*{conj:545}} holds if in every proper six-colouring of $[545]$ each colour
has a blocking pair at 546, and if it holds then so does this statement. The Lean form of this test for one word
(\lean{OneStepExtension}{no\_six\_colour\_extension\_545\_iff}) was prompted by E\c{s}er's discussion of extendible colourings and by a research note on counting Schur colourings that E\c{s}er shared with the author.
A direct computer proof like the one for five colours looks out of reach: Heule's took more than 14 CPU years, and the proof file has two petabytes \cite{Heu18}.

The following questions seem the most useful next steps.

\begin{enumerate}
\item \emph{Is there a proper word of length 545 outside the 23 families?} Every known word completes one of the 23 patterns. A
word from a different structure would show that the distance bounds of \hyperref[thm:sixty]{Theorem~\ref*{thm:sixty}} are local. By \hyperref[thm:mask]{Theorem~\ref*{thm:mask}} such a word is one that contains no dilate of $K$.
By \hyperref[thm:mod]{Theorem~\ref*{thm:mod}}, a word without modular sums would be one. So would a word that begins, up to the names of the colours, with $12132$, $12313$ or $12341$. No word of the families does, and a dilate of such a word with one of these beginnings is proper at most up to $541$, $518$ and $540$, respectively. These lengths are attained (\latestlean{Opening01202}{greatest\_unitImage\_01021} and the two similar theorems in that file).
\item \emph{Is there a word of length 545 whose only split pair is $\{182,364\}$?} It would give $S_{\mathrm{pd}}(6)\ge545$. By \hyperref[cor:one]{Corollary~\ref*{cor:one}} it would have no modular sum. The word of
length 536 in \hyperref[tab:records]{Table~\ref*{tab:records}} has this form, and so do 24 of the 273 words of length 44 with four colours. No word of the 23 families has it, by \hyperref[thm:mod]{Theorem~\ref*{thm:mod}}, so such a word would also answer question~1.
\item \emph{Can the cases with 6 or more split pairs be excluded?} The arguments for at most five pairs treat each possible set of pairs. Their number grows too fast for this to
continue, so a proof needs an argument that covers many sets at once, for instance through \hyperref[thm:normal]{Theorem~\ref*{thm:normal}}.
\item \emph{Is there a word of length 546 or more near a mirror about a larger centre?} The rules of \hyperref[sec:rules]{Section~\ref*{sec:rules}} hold for every $M$. A punctured
mirror without modular sums is known for $M=549$, and it accompanies this paper. With all colours for its two blanks and all $360$ units, its longest proper prefix has length
$357$. The same measure is $452$ for the punctured mirror of E\c{s}er's word about 546. We know of no word of length 546.
\end{enumerate}

A search for 546 can use the rules as follows. It needs only words with at least four split pairs, by \hyperref[thm:four]{Theorem~\ref*{thm:four}}. With $S(5)\le160$ the number is five, and six if \hyperref[comp:six]{Computation~\ref*{comp:six}} is also accepted. If the word is normalized, it is at least 25, by \hyperref[thm:small]{Theorem~\ref*{thm:small}}.
It should give 546 its colour first, since \hyperref[lem:block]{Lemma~\ref*{lem:block}} then splits every pair that contains this colour. A local search that starts from a known word has to change at least 60 letters. And a search should score every
candidate over all units, for the centre 546 and for other centres.

\section{Consequences for other numbers}\label{sec:cons}

A lower bound for $S(6)$ gives lower bounds for other Schur numbers, for weak Schur numbers and for Ramsey numbers.
The weak Schur number $WS(k)$ is the largest $n$ such that $[n]$ has a colouring with $k$ colours in which no $x,y$ with $x\ne y$ have the same colour as $x+y$.
\hyperref[tab:cons]{Table~\ref*{tab:cons}} lists the bounds that follow from 545. All but the one for $S(8)$ are in E\c{s}er's paper \cite[Section~5]{Ese26},
with the sources. We have not repeated those derivations. The value for $S(8)$ is weaker than the known $S(8)\ge5845$
\cite[Theorem~3.3]{Mas26}; we list it only to update version~1.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrll@{}}
\toprule
Quantity & Version 1 & From 545 & Computation & Source\\
\midrule
$R_6(3)$ & $540$ & $547$ & $545+2$ & \cite{Ese26}\\
$S(8)$ & $5\,382$ & $5\,452$ & $10\cdot545+2$ & \cite{BBG26}, \hyperref[thm:545]{Theorem~\ref*{thm:545}}\\
$S(11)$ & $204\,588$ & $207\,248$ & $380\cdot545+148$ & \cite{Ese26}, with \cite{ACP22}\\
$S(12)$ & -- & $677\,426$ & $1\,242\cdot545+536$ & \cite{Ese26}, with \cite{Mas26}\\
$S(13)$ & $2\,045\,882$ & $2\,233\,525$ & $4\,095\cdot545+1\,750$ & \cite{Ese26}, with \cite{Mas26}\\
$WS(7)$ & -- & $2\,182$ & $4\cdot545+2$ & \cite{Ese26}, with \cite{Row20}\\
$WS(10)$ & -- & $76\,336$ & $140\cdot545+36$ & \cite{Ese26}, with \cite{Mas26}\\
$WS(12)$ & -- & $828\,994$ & $4\cdot207\,248+2$ & \cite{Ese26}, with \cite{Row20}\\
$WS(13)$ & -- & $2\,709\,706$ & $4\cdot677\,426+2$ & \cite{Ese26}, with \cite{Row20}\\
$WS(14)$ & -- & $8\,934\,102$ & $4\cdot2\,233\,525+2$ & \cite{Ese26}, with \cite{Row20}\\
\bottomrule
\end{tabular}
\caption{Lower bounds that follow from $S(6)\ge545$. A dash marks a bound that version~1 did not give.}
\label{tab:cons}
\end{table}

The bound for $S(8)$ uses the recurrence $S(k+2)\ge10\,S(k)+2$ of \cite[Section~IV]{BBG26}, as in version~1. The bound for $R_6(3)$ is the classical construction:
give the edge $\{a,b\}$ of the complete graph on $0,1,\dots,545$ the colour of $|a-b|$. A triangle $a<b<d$ in one colour would give
the sum $(b-a)+(d-b)=d-a$ in one colour.

\section{Checks, data and tools}\label{sec:data}

\paragraph{Checking the words.} With the letters of a word as a string \texttt{W}, the following Python program prints the length, the letters used and the list of
violations, which is empty for each word in this paper.
\begin{verbatim}
w, n = " " + W, len(W)
bad = [(x, y) for x in range(1, n // 2 + 1) for y in range(x, n - x + 1)
       if w[x] == w[y] == w[x + y]]
print(n, sorted(set(W)), bad)
\end{verbatim}
The SHA-256 values of the four strings, in the names used here and without a final newline (version~1 gives the value with the newline), are:
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}
\hyperref[tab:W]{Table~\ref*{tab:W}} & \texttt{\HashW}\\
\hyperref[tab:E]{Table~\ref*{tab:E}} & \texttt{\HashE}\\
\hyperref[tab:G]{Table~\ref*{tab:G}} & \texttt{\HashG}\\
\hyperref[tab:O]{Table~\ref*{tab:O}} & \texttt{\HashO}
\end{tabular}
\end{center}

\paragraph{Lean.} The file \texttt{lean/SchurSix538.lean} in the repository of this paper proves that $[538]$ has a proper six-colouring, which means $S(6)\ge538$; see
\url{https://github.com/mysticflounder/schur-538}. The folder \texttt{lean-upper-bound} there proves $S(6)\le1836$, and $S_{\mathrm{pd}}(k)\le S_{\mathrm{mod}}(k)$ for every $k$. The statements marked \emph{Lean} are in
\url{https://github.com/mysticflounder/schur-numbers-research} at commit
\repo{README.md}{4e93a397}; the links in the text go to that commit. \hyperref[thm:small]{Theorem~\ref*{thm:small}} and its links are at the later commit \newlean{TerminalNoSmall546}{91ce06d5}. Theorems~\ref{thm:components}, \ref{thm:mask} and~\ref{thm:mod}, the largest numbers of split pairs and modular sums in \hyperref[comp:patterns]{Computation~\ref*{comp:patterns}}, the results on $26$ terminal positions up to the number $1\,607$, and the three beginnings in question~1 of \hyperref[sec:open]{Section~\ref*{sec:open}} are at commit \latest{README.md}{fc30d5a5}. The Lean proofs for the number $1\,098$, for the first row on $K_{\max}=26$ and the row on $K_{\max}=27$ to $32$, for the rows on at most four and at most six split pairs in \hyperref[tab:obstructions]{Table~\ref*{tab:obstructions}} and for the last row of \hyperref[tab:obstructions]{Table~\ref*{tab:obstructions}} are at commit \newest{README.md}{e10b995e}. \hyperref[thm:four]{Theorem~\ref*{thm:four}} is in E\c{s}er's fork
\url{https://github.com/Hephaestus-Zero/schur-numbers-research} at commit \fork{research/four-mixed-computation/README.md}{cb4dd66a}. The lemmas and propositions of \hyperref[sec:rules]{Section~\ref*{sec:rules}} are proved here on paper.

\paragraph{Computations and figures.} The programs that made the figures, and that checked Computations~\ref{comp:recipe} and~\ref{comp:list} and the statement about \hyperref[comp:patterns]{Computation~\ref*{comp:patterns}} that every known word completes a pattern, are
in the folder \texttt{paper} of the repository of this paper, together with the public words. The program \texttt{known.py} made the counts over all known words, from our database. The program \texttt{one\_split.py} is the SAT check mentioned after \hyperref[thm:mod]{Theorem~\ref*{thm:mod}}, and \texttt{five.py} that of \hyperref[comp:five]{Computation~\ref*{comp:five}}. The program \texttt{check.py} compares the numbers that the text states about the words with the words and with the stored counts. It also checks Computations~\ref{comp:common} and~\ref{comp:mask}, the finite check in the proof of \hyperref[cor:mask]{Corollary~\ref*{cor:mask}}, the statements on $K$ and patterns 1 and 2 in the comparison with five colours, the numbers $1\,617$ and $1\,607$ of combinations for $26$ terminal positions, and the distances and split pairs in the descriptions of the families. The patterns
come from the script \repo{research/edit-bound-545/scan.py}{scan.py} of the repository \cite{SNR}. The number of completions in \hyperref[comp:patterns]{Computation~\ref*{comp:patterns}} and \hyperref[comp:box]{Computation~\ref*{comp:box}} are
results of that repository, and Computations~\ref{comp:six}, \ref{comp:fourfree} and~\ref{comp:deficient} are from E\c{s}er's fork of it. We cite these five from there.

\paragraph{Use of AI tools.} The author directed the work and takes responsibility for the content. AI systems were used throughout. \hyperref[app:ai]{Appendix~\ref*{app:ai}} names the models behind the word of length 538 and
has the author's statement on them. For this version, Claude (Anthropic; Claude Opus~5.6) wrote the programs, the figures and the text under the direction of the author; Sections A.1 to A.5 are from a draft of 9~December 2026, which Claude Opus~5.5 wrote.
The author states (21~December 2026) that the models used for the programs, checks, figures and text of this version were also generally available releases,
reached through public interfaces under the author's own accounts, and that no internal model and no model with reduced safeguards was used.
The repository \cite{SNR} contains work by several AI systems and by E\c{s}er. The words of Tables~\ref{tab:E} and~\ref{tab:G} were found by AI systems as described in \hyperref[sec:545]{Section~\ref*{sec:545}}.

\appendix
\renewcommand{\thetheorem}{A\arabic{theorem}}
\section{The program that found the word of length 538}\label{app:program}

Version~1 gave the word $W$ of \hyperref[tab:W]{Table~\ref*{tab:W}} without an account of the search. This appendix gives that account, for the search as it was in November 2026.
\hyperref[thm:538]{Theorem~\ref*{thm:538}} does not depend on it. The records of the search are not public. We keep the
word of the program, \emph{palindrome}. On $[M-1]$, a palindrome about $M$ is what \hyperref[sec:rules]{Section~\ref*{sec:rules}} calls a mirror about $M$.

\subsection{The shape of the word}\label{the-shape-of-the-word}

Write \(c(x)\) for letter \(x\) of \(W\), and
\(\mathrm{fold}(x)=\min(x,539-x)\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \(c(x)=c(539-x)\) holds for 255 of the 269 pairs \(\{x,539-x\}\) with
  \(1\le x\le 269\).
\item
  The letter 6 occurs only at the positions \(145,\dots,394\), which are
  the positions with \(\mathrm{fold}(x)\ge 145\). It fills 134 of these
  250 positions. The positions \(1,\dots,144\) and \(395,\dots,538\)
  carry only the letters 1 to 5.
\item
  The letters 1, 2, 4, 5, 3, 6 occur first at the positions 1, 2, 4, 5,
  6, 145. The letter 3 occurs only at positions with
  \(\mathrm{fold}(x)\ge 6\).
\item
  Start from the first 487 letters of \(W\), and give each next position
  \(z\) the letter that makes the fewest new monochromatic triples
  \(x+y=z\), the smallest such letter on a tie. This rebuilds \(W\)
  exactly. At 47 of the 51 added positions, only one letter makes no new
  monochromatic triple.
\end{enumerate}

So \(W\) is close to a palindrome about 539, with the letter 6 in a
middle block. The certificate word of \cite{CZL26}, of length 537, has
the same shape: it is a palindrome about 538, and its sixth letter
occurs only at the positions 151 to 387. Fredricksen and Sweet obtained
their bounds from symmetric sum-free partitions \cite{FS00}.

\subsection{Two lemmas}\label{two-lemmas}

A \(k\)-colouring \(c\) of \([1,N]\) is \emph{proper} when there are no
\(x,y\ge 1\) with \(x+y\le N\) and \(c(x)=c(y)=c(x+y)\); such \(x\),
\(y\), \(x+y\) form a \emph{monochromatic triple}, in either order of
\(x\) and \(y\). It is a \emph{palindrome about \(M\)} when
\(c(x)=c(M-x)\) whenever \(x\) and \(M-x\) both lie in \([1,N]\).

\textbf{Lemma A1 (Schur's lift).} Let \(c\) be a proper \(k\)-colouring
of \([1,m]\). Give the positions \(1,\dots,m\) the colours of \(c\), the
positions \(m+1,\dots,2m+1\) a new colour \(k+1\), and the position
\(2m+1+i\) the colour \(c(i)\) for \(1\le i\le m\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  This is a proper \((k+1)\)-colouring of \([1,3m+1]\).
\item
  If \(c\) is a palindrome about \(m+1\), the lifted colouring is a
  palindrome about \(3m+2\).
\end{enumerate}

\emph{Proof.} (a) The new colour is on \([m+1,2m+1]\), and
\(2(m+1)>2m+1\), so it has no monochromatic triple. Take a monochromatic
triple \(x\le y<z=x+y\) in an old colour. The old colours are on
\([1,m]\) and on the top block \([2m+2,3m+1]\). The triple does not lie
inside \([1,m]\), because \(c\) is proper, so \(z\) is in the top block:
\(z=2m+1+i\). Since \(x\le y\), we have \(x\le(3m+1)/2<2m+2\), so \(x\)
is in \([1,m]\). Then \(y\ge 2m+2-m\), so \(y\) is in the top block too:
\(y=2m+1+j\) with \(j<i\). Then \(x=i-j\), and \(c(x)=c(j)=c(i)\), so
\(x\), \(j\), \(i\) is a monochromatic triple of \(c\), which is not
possible. (b) For \(x\in[1,m]\), the position \(3m+2-x=2m+1+(m+1-x)\)
has the colour \(c(m+1-x)=c(x)\). For \(x\in[m+1,2m+1]\), the position
\(3m+2-x\) is in \([m+1,2m+1]\) too, and both have the new colour.
\(\square\)

This is Schur's recursion \(S(k+1)\ge 3S(k)+1\) \cite{Sch16}.

On \([1,M-1]\), a palindrome about \(M\) is what
\hyperref[sec:rules]{Section~\ref*{sec:rules}} calls a mirror about
\(M\). The program uses three facts from that section. By
\hyperref[lem:mirror]{Lemma~\ref*{lem:mirror}} a proper palindrome about
\(N+1\) on \([1,N]\) has no monochromatic solution of \(x+y\equiv z\)
modulo \(N+1\), and a palindrome without such solutions is proper. By
\hyperref[lem:three]{Lemma~\ref*{lem:three}} no palindrome about \(N+1\)
on \([1,N]\) is proper when 3 divides \(N+1\). By
\hyperref[lem:block]{Lemma~\ref*{lem:block}} none of the \(k\) colours
of a proper palindrome about \(L+1\) on \([1,L]\) that uses all \(k\)
can be given to the position \(L+1\).

The first fact is the link between palindromes and symmetric sum-free
partitions that \cite{FS00} use. So a search over proper palindromes
about \(N+1\) is a search for partitions of
\(\mathbb{Z}_{N+1}\setminus\{0\}\) into \(k\) symmetric sum-free sets,
with one unknown for each pair \(\{x,N+1-x\}\).

\textbf{Lemma A2.} Let \(c\) be a palindrome about \(N+1\) on \([1,N]\),
and write a solution of \(x+y=z\) with \(x\le y\) and \(z\le N\) through
its fold values
\((\mathrm{fold}(x),\mathrm{fold}(y),\mathrm{fold}(z))\), where now
\(\mathrm{fold}(x)=\min(x,N+1-x)\). All three are equal only when
\(3\mid N+1\) and \(x=y=(N+1)/3\). When exactly two of them are equal,
the solution is a monochromatic triple when the two distinct fold values
have the same colour, and is not one when they have different colours.

\emph{Proof.} If \(\mathrm{fold}(x)=\mathrm{fold}(y)\) with \(x\ne y\),
then \(y=N+1-x\) and \(z=N+1>N\), which is not possible. So all three
fold values are equal only when \(x=y\), and then
\(\mathrm{fold}(2x)=\mathrm{fold}(x)\) forces \(2x=N+1-x\). The colour
of a position is the colour of its fold value, which gives the second
statement. \(\square\)

By Lemma A2, when \(3\nmid N+1\), a proper palindrome about \(N+1\) is a
colouring of the fold values \(1,\dots,\lfloor (N+1)/2\rfloor\) in which
each solution gives either the constraint ``these two fold values differ
in colour'' or the constraint ``these three fold values are not all of
one colour''. For the length 538, two centres next to 539 are ruled out.
A proper colouring of \([1,538]\) is not a palindrome about 540: the
positions 180 and \(360=540-180\) lie in \([1,538]\), so
\(c(360)=c(180)\), and \(180\), \(180\), \(360\) is a monochromatic
triple. A proper palindrome about 538 on \([1,537]\) that uses all six
colours does not extend to 538
(\hyperref[lem:block]{Lemma~\ref*{lem:block}}). The centre 539 of \(W\)
lies between them.

\subsection{The program search}\label{the-program-search}

\(W\) was found by an iterative program search, run at \(n=538\), whose
loop follows FunSearch \cite{RBN24}: a pretrained language model is
paired with an automated evaluator, and the programs are kept on
islands. Language models wrote programs in Python, and a fixed evaluator
ran each program and gave it a score. A program had to define a function
\texttt{search}, with the arguments \(n\) and a CPU budget, that reports
colourings of \([1,n]\). The evaluator completed each reported colouring
by the rule of A.1(d) and scored it by \(L+1/(1+t)\), where \(L\) is the
length of the longest proper prefix of the completed colouring and \(t\)
is its number of monochromatic triples; a proper colouring of \([1,n]\)
scores \(n\). In the run that wrote the program below, a program's score
was the mean over five runs. The loop kept eight islands of programs.
Each step drew two parents from one island, a program of score \(s\)
with weight \(e^{(s-s^*)/10}\), where \(s^*\) is the best score of the
island, and asked a model for a better program.

The prompt of the run that wrote the program below stated the problem
with \(x=y\) allowed, the record 537 and the scoring rule. It suggested
depth-first search with good ordering, constraint propagation, restarts
and randomisation; a symmetry such as giving \(x\) and \(n+1-x\) the
same colour, which for \(n=538\) is a palindrome about 539; and rules
that restrict which colours may appear at which positions. It stated
that a palindrome about 538 cannot reach 538, which follows from
\hyperref[lem:block]{Lemma~\ref*{lem:block}} because a palindrome of
length 537 uses all six colours \cite{Heu18}, and that the symmetry
\(c(a)=c(539-a)\) is not ruled out by this argument. It also listed
starts of length 120 of known colourings for which a SAT solver had
reported no completion to 538, without checked proofs, and four of the
eight islands took only programs whose output stayed far from these
starts.

The program that found \(W\) is number 1076 in the logs of the search.
It holds no colouring data and no fixed random seed. Some of its later
runs used a copy that stops at 0.70 of its budget; up to that point the
two are the same, and \(W\) was found by this copy. Its stages, with
their time limits in a run with a budget of 30 CPU seconds, are these.

{\def\LTcaptype{none}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Time limit
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What it computes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lemmas
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Lift and palindromic growth, \(k=2,3,4,5\) & 0.15, 0.3, 0.9, 6.6 s &
from the word 1, palindromes of length up to 4, 13, 43, 160 & A1,
\ref{lem:mirror}, \ref{lem:three}, A2 \\
Lift to six colours & -- & \(m+(m+1)+m\) letters & A1 \\
Palindromic growth, \(k=6\) & 12 s & palindromes about \(L+1\), \(L\)
growing up to \(n\) & \ref{lem:mirror}, \ref{lem:three},
\ref{lem:block}, A2 \\
Ordinary growth & 19.5 s & local search on \([1,L]\), \(L\) growing by
one & -- \\
Final search & 21 s & depth-first search from a cut 3 to 80 letters
before the end of the best proper prefix & -- \\
\end{longtable}
}

\subsection{How the lemmas enter program
1076}\label{how-the-lemmas-enter-program-1076}

The names in parentheses are the names of the functions in the program.

\emph{The lifts (main flow; Lemma A1).} The program starts from the
one-letter word 1. For \(k=2,\dots,6\) it lifts the current word of
length \(m\) to \(m+(m+1)+m\) letters, with the new colour \(k\) in the
middle block. By Lemma A1(a) each lift is proper. The word 1 is a
palindrome about 2. A palindromic stage returns either its seed, which
is a lift, or a word that \texttt{sym\_solve} built as a palindrome
about its length plus one. So, by induction over the stages with Lemma
A1(b), each lift is a palindrome about \(3m+2\), each palindromic stage
starts from a palindrome, and each word it returns is a palindrome about
its length plus one. The last lift fixes the frame of the six-colour
word: the colour 6 fills \([m+1,2m+1]\), and with \(m=144\) it starts at
145, as in \(W\) (A.1(b)).

\emph{The targets (main flow;
\hyperref[lem:three]{Lemma~\ref*{lem:three}}).} After the lift to \(k\)
colours, the palindromic stage grows the word towards 4, 13, 43 or 160.
The targets 4, 13 and 160 are \(S(2)\), \(S(3)\) and \(S(5)\)
\cite{Heu18}, and \(3\nmid 161\). The target 43 is the largest
\(L\le S(4)=44\) \cite{Heu18} with \(3\nmid L+1\): by
\hyperref[lem:three]{Lemma~\ref*{lem:three}} no proper palindrome of
length 44 about 45 exists, because \(3\mid 45\).

\emph{The choice of lengths (\texttt{sym\_grow};
\hyperref[lem:three]{Lemma~\ref*{lem:three}} and
\hyperref[lem:block]{Lemma~\ref*{lem:block}}).} The palindromic stages
try lengths \(L\) that grow by a step that doubles after a success, up
to 16, and halves after a failure. A length \(L\) with \(3\mid L+1\) is
skipped, because by \hyperref[lem:three]{Lemma~\ref*{lem:three}} no
proper palindrome about \(L+1\) exists. The length \(L=n-1\) is replaced
by \(n\), because by \hyperref[lem:block]{Lemma~\ref*{lem:block}} a
palindrome about \(n\) on \([1,n-1]\) that uses all six colours does not
extend to \(n\). At \(n=538\) neither lemma rules out a length that is
tried. At \(n=539\) the replacement gives \(L=539\), which the program
does not check again, and \(3\mid 540\). So by
\hyperref[lem:three]{Lemma~\ref*{lem:three}} each try at 539 fails at
once, and the longest palindrome this stage can return has length 537.

\emph{One length (\texttt{sym\_solve};
\hyperref[lem:mirror]{Lemma~\ref*{lem:mirror}} and Lemma A2).} For a
length \(L\), the program keeps one variable for each fold value
\(1,\dots,\lfloor (L+1)/2\rfloor\), and builds the word as the left half
followed by its reverse, with the middle letter written once when \(L\)
is odd. By \hyperref[lem:mirror]{Lemma~\ref*{lem:mirror}} this is a
search for a partition of \(\mathbb{Z}_{L+1}\setminus\{0\}\) into
symmetric sum-free sets, with about half as many unknowns as positions.
By Lemma A2 each solution of \(x+y=z\) with \(z\le L\) becomes a
constraint on two or three fold values: ``these two differ in colour''
or ``these three are not all of one colour''. A constraint on a single
fold value occurs only when \(3\mid L+1\); the program then returns at
once. At \(n=538\) no length that \texttt{sym\_grow} passes has this
form, so a failure there is a timeout; at \(n=539\) the length 539 has
it. The constraints are solved by a min-conflicts tabu search whose
constraint weights grow while no move lowers the weighted cost. The
solution for one length seeds the search for the next, so the centre
\(L+1\) moves outward.

\emph{The reports (\texttt{publish};
\hyperref[lem:block]{Lemma~\ref*{lem:block}} and A.1(d)).} Each
palindrome of the six-colour stage is completed to length \(n\) by the
evaluator's rule of A.1(d) and reported. A palindrome about \(L+1\) on
\([1,L]\) that uses all six colours leaves no colour free at \(L+1\)
(\hyperref[lem:block]{Lemma~\ref*{lem:block}}), so its completion has a
monochromatic triple there, and its score has integer part \(L\). The
scores 433, 441, 457, 474 and 490 of the run in A.5 are therefore the
lengths of the lift (433) and of the palindromes found (441 to 490).

\emph{Ordinary growth and final search (\texttt{grow}, \texttt{fc\_dfs};
no lemma).} These stages use no symmetry. The ordinary stage takes the
longest proper prefix of the best report and adds positions one at a
time. When a monochromatic triple appears, it may change any position,
not only the new one, by a weighted tabu search with a bounded exact
repair of small sets of monochromatic triples.
\hyperref[lem:block]{Lemma~\ref*{lem:block}} acts at its start: when
that prefix is a palindrome about \(L+1\) that uses all six colours, no
letter fits at \(L+1\), so the stage must change earlier letters (A.5,
item 3). The final search frees the letters from a cut 3 to 80 positions
before the end of the best proper prefix and runs a depth-first search
with forward checking. Before it reports a word, each stage completes it
by the rule of A.1(d).

\subsection{\texorpdfstring{The run that found
\(W\)}{The run that found W}}\label{the-run-that-found-w}

The record of the run holds \(W\), its budget of 30 CPU seconds, its
best scores with their CPU times, and bookkeeping such as the program
hash, the date and the host. Without their fractional parts, the scores
are 433 at 6.672 s, 441 at 6.698 s, 457 at 6.721 s, 474 at 6.895 s, 490
at 6.94 s and 538 at 13.051 s. No intermediate word was kept, so the
following is a reading of that record with the lemmas and the program,
not a replay.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(433=3\cdot 144+1\). The five-colour stage ended at its time limit
  with a palindrome of length 144, not 160, and Lemma A1 lifted it. This
  agrees with the first use of the letter 6 at 145 (A.1(b) and (c)).
\item
  The report with score 490 is a palindrome about 491, which
  \hyperref[lem:three]{Lemma~\ref*{lem:three}} does not rule out, since
  \(3\nmid 491\).
\item
  The palindrome about 491 uses all six colours, since its length 490
  exceeds \(S(5)=160\) \cite{Heu18}, so by
  \hyperref[lem:block]{Lemma~\ref*{lem:block}} none of the six colours
  fits at 491. The ordinary stage, which started at 12 s, therefore had
  to change earlier letters. \(W\) agrees with the mirror about 491 on
  only 80 of the 245 pairs \(\{x,491-x\}\), so at least 165 letters
  changed, and \(W\) is close to a palindrome about 539 instead
  (A.1(a)).
\item
  By A.1(d), the first 487 letters of \(W\) determine the rest under the
  completion rule. If the program ran as written, the 538 report is the
  completion of the first proper word of 491 letters that the ordinary
  stage reached, about 1 s after it started.
\end{enumerate}

Apart from its five runs in the search itself, program 1076 and its copy
have 20,742 recorded runs (708,970 CPU seconds): 11,725 runs at
\(n=538\) with budgets from 15 to 240 CPU seconds, and 9,017 runs of the
copy at \(n=539\) with a budget of 60 CPU seconds. At \(n=539\) the
palindromic stage stops at length 537 at most, since it skips 538
(\hyperref[lem:block]{Lemma~\ref*{lem:block}}) and \(3\mid 540\). These
runs found four distinct proper words of length 538, three of them at
\(n=539\). The first score of a run gives the length \(m\) of its
five-colour palindrome: the first report is the lift, a palindrome about
\(3m+2\) of length \(3m+1\) that uses all six colours when \(m>S(4)\),
so by \hyperref[lem:block]{Lemma~\ref*{lem:block}} its completion has a
monochromatic triple at \(3m+2\), and the score has integer part
\(3m+1\). Every run that reached a proper word of length at least 537
had \(m=144\) (6 of the 8,205 runs with \(m=144\)), and none of the
12,537 runs with \(m=160\) did. Whether the shorter five-colour frame is
needed for such a word, and why, is not known.

Not known either: the path from the palindrome about 491 to \(W\); why
the ordinary stage moved to the centre 539, to which the prompt had
pointed; and whether a direct search for proper palindromes about 539
finds such a word.

\subsection{Models used for the word of length 538}\label{app:ai}
The author made this statement on 9 December 2026, for the work up to
that date:

\begin{quote}
The author states that all models used for this work were generally
available releases, and that no internal model and no model with reduced
safeguards was used at any step: not in the program search, the checks,
the Lean proof or the writing of this note. The models were reached
through public interfaces under the author's own accounts: the
\texttt{claude}, \texttt{codex} and \texttt{muse} command-line tools and
the public Anthropic API.
\end{quote}

The word was found by a run of the program of this appendix, whose
development the author directed; no model produced the word itself. AI
models wrote the program. Its line of descent, as reconstructed from the
logs of three runs of the search and one link between two of them that
is recorded in the project's notes, has programs by the Claude models
\texttt{claude-haiku-5-5}, \texttt{claude-opus-5-5} and
\texttt{claude-fable-5-1} (Anthropic) and by the GPT models
\texttt{gpt-5.6-sol}, \texttt{gpt-6.1-sol}, \texttt{gpt-6.1-terra} and
\texttt{gpt-6-astra} (OpenAI, through \texttt{codex}). Program 1076 was
written by \texttt{claude-fable-5-1}. What it runs in the first 0.65 of
its budget, which includes the time at which \(W\) appeared, is the
same, apart from comments, as in an ancestor written by
\texttt{claude-haiku-5-5}. The present code of its lift and palindromic
stages has been unchanged since an ancestor written by
\texttt{gpt-6.1-terra}, and the completion rule is the evaluator's. The
run that wrote program 1076 also used the models
\texttt{muse-wonder-full-1.0}, \texttt{muse-wonder-1.0} and
\texttt{muse-spark-1.3} through \texttt{muse}; no program of theirs is
in the line of descent of program 1076. The computer checks, the Lean
formalization, the text of version 1 and Sections A.1 to A.5 were
produced with the AI system Claude (Anthropic; model Claude Opus 5.5)
under the direction of the author. Separate agents of the same model
audited the word, the Lean theorem and the partitions behind the bounds
of version 1 for \(S(8)\), \(S(11)\) and \(S(13)\) with their own code.
The author has checked the content and takes responsibility for it.

\end{document}